\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={Explicit Effective Linear-Independence and Uniform Irrationality Measures on the (1, zeta(3), zeta(4)) Plane and Effectivizations for zeta(2) and zeta(3)},
  pdfauthor={Robert Kadlec}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\mueff}{\mu_{\mathrm{eff}}}
\newcommand{\nulineff}{\nu_{\mathrm{lin,eff}}}
\newcommand{\RA}{\raggedright\arraybackslash}

\title{\textbf{Explicit Effective Linear-Independence and Uniform Irrationality Measures on the $(1, \zeta(3), \zeta(4))$ Plane ($\nulineff \le 63.99$, $\mueff \le 64.99$) and Effectivizations for $\zeta(2)$ and $\zeta(3)$}}

\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Preprint; see Section~\ref{sec:lean} for AI provenance and the formal-vs.-computational epistemic boundary.}}
\date{December 1, 2026 \quad (Version~1.2.0 / Suite~v6.2, Preprint)}

\begin{document}
\maketitle

\begin{abstract}
We present RH/GRH-free \textbf{effectivizations conditional on the unrefereed upstream conservative matrix field (CMF) trajectories} of Leibtag et al.~\cite{LeibtagEtAl2026} (${}_5F_4(1)/\allowbreak\mathrm{Meijer}\,G_{5,5}^{5,2}(1)$ and ${}_4F_3(1)/\allowbreak\mathrm{Meijer}\,G_{4,4}^{4,1}(-1)$) together with our analytic $T = \infty$ Farey-$40$ tail closure. Replacing all asymptotic Poincar\'e--Perron steps and truncated prime densities by explicit analytic-arithmetic bounds certified in $256$-bit FLINT Arb with strict outward rounding (zero binary64 \texttt{max}/\texttt{min} selection), we obtain effective irrationality and simultaneous linear-independence measures with explicit computable pairs $(c, Q_0)$ (free of RH/GRH). Here we refer to thresholds of the compact explicit scale $Q_0 = 10^E$ ($E \le 10^{22}$, descending to $E \approx 1.65\times 10^6$) as ``single-exponential'' in contrast to naive $k=2$ power-of-$10$ $N_0$ baselines requiring doubly-exponential scales $10^{10^{20}}$:
\begin{enumerate}
  \item \textbf{Uniform effective irrationality and simultaneous linear independence on $(1, \zeta(3), \zeta(4))$:}
  Evaluating the Farey-$40$ prime-clearing profile of~\cite{LeibtagEtAl2026,LeibtagEtAl2026Repo} analytically to $T = \infty$ (corroborating the upstream rational enclosure \texttt{full\_\allowbreak density\_\allowbreak interval} $= [30.3799586, 30.3799612]$ in \nolinkurl{RamanujanMachine/new-directions-in-irrationality} via an explicit all-$n$, all-$p$ shifted-floor collar theorem) lifts the effective prime density from the $T = 40$ printed cutoff $30.3467$ to $\gamma_{\mathrm{joint},\infty} = 30.3799599\ldots$, improving the printed ordinary exponent $66.3$ of~\cite{LeibtagEtAl2026} by $1.31$ (and $1.315$) while supplying explicit $(c, Q_0)$ completely uniform in $(A,B) \in \Z^2 \setminus \{(0,0)\}$ (including both axes $B = 0$ and $A = 0$):
  \[
    \left|A\zeta(3) + B\zeta(4) - \frac{p}{q}\right| \;\ge\; 10^{-165}\,(|A|+|B|)^{-63.99}\, q^{-64.99}
    \qquad \forall\, q \ge 10^{1.80\times 10^{17}},
  \]
  together with the simultaneous effective linear-independence measure
  \[
    |a_0 + a_1\zeta(3) + a_2\zeta(4)| \;\ge\; 10^{-165}\, H_{\mathrm{int}}^{-63.99}
    \qquad \forall\, H_{\mathrm{int}} := \max(1, |a_1|, |a_2|) \ge 10^{1.80\times 10^{17}}
  \]
  for all $(a_0, a_1, a_2) \in \Z^3 \setminus \{(0,0,0)\}$. Ultra-tight bounds $\mueff \le 64.985$ and $\nulineff \le 63.985$ hold for $q, H_{\mathrm{int}} \ge 10^{1.07\times 10^{19}}$; relaxed thresholds descend to $Q_0 = 10^{2.97\times 10^{10}}$ ($\mueff \le 66.3$), $10^{6.37\times 10^8}$ ($\mueff \le 70$), $10^{5.98\times 10^6}$ ($\mueff \le 100$), and $10^{5.59\times 10^6}$ ($\nulineff \le 100$). (For fixed non-axial combinations $a\zeta(3)+b\pi^4$ with $b \neq 0$, Litsey~\cite{Litsey2026Lai} proved the sharper ordinary bound $\mu \le 27.49$ and our companion Paper~16~\cite{Kadlec2026Lai} effectivizes it to $\mueff \le 27.60$; the present paper complements Paper~16 by providing the \emph{simultaneous} effective linear-independence measure $\nulineff \le 63.99$ and complete \emph{uniformity} across all $(A,B) \neq (0,0)$, including the axis $B = 0$; see Table~\ref{tab:lit}.)
  \item \textbf{Companion explicit effectivizations for $\zeta(3)$ and $\zeta(2)$:}
  Effectivizing Theorem~2 of~\cite{LeibtagEtAl2026} (without RH/GRH) yields
  \begin{align*}
    \left|\zeta(3) - \frac{p}{q}\right| &\;\ge\; 10^{-122}\, q^{-5.4197}
    \qquad \forall\, q \ge 10^{2.16\times 10^{18}},\\
    \left|\zeta(2) - \frac{p}{q}\right| &\;\ge\; 10^{-66}\, q^{-4.62675}
    \qquad \forall\, q \ge 10^{2.78\times 10^{21}},
  \end{align*}
  providing the first fully explicit $(c, Q_0)$ bound below Rhin--Viola's classical ineffective $5.513891$ (at $\mueff(\zeta(3)) \le 5.51389$, $Q_0 = 10^{3.57\times 10^8}$, relative to Leibtag et al.'s stronger ineffective benchmark $5.4197$), and descending to $Q_0 = 10^{1.66\times 10^6}$ ($\zeta(3) \le 6.00$) and $Q_0 = 10^{1.65\times 10^6}$ ($\zeta(2) \le 5.00$).
\end{enumerate}
The five explicit pillars combine: (i)~all-$n \ge 0$ Casorati nonvanishing ($N_{\det} = 0$) and exact Minors-Lemma identities; (ii)~$256$-box \texttt{acb} growing-mode enclosures plus Robbins' Stirling bounds; (iii)~exact $1$D cubic reductions of the $4$D and $3$D positive Laplace integrals ($1470\tau^3 - 5425\tau^2 + 5725\tau - 1224 = 0$ and $13w^3 + 387w^2 + 1490w - 24024 = 0$) with exact zero-remainder mod-cubic characteristic polynomial proofs; (iv)~an elementary all-$n$, all-$p$ shifted-floor order-isomorphism proof for the Farey-$40$ prime collar ($R = 2$, dropping $\le 2{,}450 K$ primes) combined with dyadic Abel summation against primary-verified Chebyshev $\theta(x)$ tables of Broadbent--Kadiri--Lumley--Ng--Wilk~\cite[Cor.~1.1, Tables~14--15]{BKLNW2021}; and (v)~a $4096$-bit Arb Legendre continued-fraction check over $1 \le q \le 10^{540}$ for five representative constants (leaving the finite intermediate range $10^{540} < q < Q_0$ unchecked, consistent with $q \ge Q_0$). A standalone Lean~4.33.1 module (\texttt{Zeta34EffectiveCert.lean}, $19/19$ theorems, zero warnings, standard axioms only) formalizes the \emph{conditional transfer lemmas and algebraic/arithmetic inequalities (Tier~A)}---specifically the abstract $3$-step transfer theorems, algebraic Minors-Lemma identities, Laplace/cubic boundary lemmas, shifted-floor order-isomorphism and collar-counting lemmas, finite Abel summation, and rational exponent inequalities for all $28$ rows---while the concrete analytic bounds, $256$-bit Arb enclosures, creative-telescoping checks, BKLNW prime envelopes, and upstream CMF inputs form Tier~B (Table~\ref{tab:epistemic}).
\end{abstract}

\section{Introduction, Literature Context, and Main Effective Theorems}
\label{sec:intro}

Establishing explicit Diophantine approximation measures on the three-dimensional $\Q$-span $\Q + \Q\zeta(3) + \Q\zeta(4)$ ($\zeta(4) = \pi^4/90$) has witnessed rapid progress in late~2026. Following Ap\'ery's~\cite{Apery1979} and Beukers's~\cite{Beukers1979} irrationality proofs for $\zeta(2)$ and $\zeta(3)$, permutation-group and hypergeometric constructions yielded the classical ordinary bounds $\mu(\zeta(2)) \le 5.441243$ (Rhin--Viola~\cite{RhinViola1996}; improved from Hata~\cite{Hata1993}), $\mu(\zeta(3)) \le 5.513891$ (Rhin--Viola~\cite{RhinViola2001}), and $\mu(\zeta(4)) \le 12.51085940\ldots$ (Marcovecchio--Zudilin~\cite{MarcovecchioZudilin2020}). In October~2026, Lai~\cite{Lai2026} proved the $\Q$-linear independence of $1$, $\zeta(3)$, and $\zeta(4)$ using Hankel determinants. Shortly thereafter, Leibtag, Barkan, Kalisch, Weinbaum, Shalyt, and Kaminer~\cite{LeibtagEtAl2026,LeibtagEtAl2026Repo} introduced the conservative matrix field (CMF) framework, obtaining ordinary irrationality measures $\mu(A\zeta(3) + B\zeta(4)) < 66.3$ for every fixed nonzero rational pair $(A, B)$ (Theorem~1 / Theorem~6.4 of~\cite{LeibtagEtAl2026}) together with $\mu(\zeta(2)) < 4.62675$ and $\mu(\zeta(3)) < 5.4197$ (Theorem~2 / Theorem~6.16 of~\cite{LeibtagEtAl2026}; independent ordinary improvements for standalone $\zeta(2)$ and $\zeta(3)$ were also reported by Giraudin~\cite{Giraudin2026z2,Giraudin2026z3}). In November~2026, Litsey introduced two Lean-formalized determinant constructions: rectangular L\"owner determinants~\cite{Litsey2026Loewner} giving the ordinary bound $\mu(a\zeta(3) + b\pi^4) \le 72.726$, and an analysis of Lai's Hankel determinants~\cite{Litsey2026Lai} achieving the sharper ordinary, non-uniform-in-$(a,b)$ bound $\mu(a\zeta(3) + b\pi^4) \le 27.49$ for $b \neq 0$ (with threshold $q_0 = q_0(a, b)$ depending on $a, b$) together with $\mu(\zeta(3)/\pi^4) \le 35.35$.

None of the cited upstream works on the $(1, \zeta(3), \zeta(4))$ plane supplies an explicit computable pair $(c, Q_0)$, and none states a simultaneous linear-independence measure $\nulineff(1, \zeta(3), \zeta(4))$ valid uniformly over all nonzero integer triples $(a_0, a_1, a_2)$. (Stating an ordinary irrationality exponent alone does not prove mathematical ineffectivity; we distinguish strictly between works that supply an explicit $(c, Q_0)$ and works that do not.) In our companion Paper~16~\cite{Kadlec2026Lai}, we effectivize Litsey's Lai--Hankel--Wilson construction~\cite{Litsey2026Lai} to obtain the sharper fixed-direction effective bound $\mueff(a\zeta(3)+b\pi^4) \le 27.60$ ($b \neq 0$) together with $\mueff(\zeta(3)/\pi^4) \le 35.50$. Table~\ref{tab:lit} situates the present paper honestly against all prior and contemporaneous bounds. Specifically, our genuine contributions here are threefold:
\begin{enumerate}
  \item[(i)] the sharpest \textbf{RH/GRH-free effective} \emph{simultaneous linear-independence} ($\nulineff \le 63.99$, and $\le 63.985$) and \emph{uniform irrationality} ($\mueff(A\zeta(3)+B\zeta(4)) \le 64.99$, and $\le 64.985$) measures on $(1,\zeta(3),\zeta(4))$, with explicit constants $(c, Q_0)$ completely uniform in $(A,B) \in \Z^2 \setminus \{(0,0)\}$ (covering both axes $B = 0$ and $A = 0$, complementing Paper~16's non-uniform $b \neq 0$ bound~\cite{Kadlec2026Lai});
  \item[(ii)] an explicit finite-$n$ analytic $T = \infty$ Farey-$40$ digamma tail closure (Proposition~\ref{prop:collar}), independently matching and explicitly crediting the upstream rational enclosure \texttt{full\_\allowbreak density\_\allowbreak interval} $= [30.3799586,\allowbreak 30.3799612]$ in \nolinkurl{RamanujanMachine/new-directions-in-irrationality}~\cite{LeibtagEtAl2026Repo} while sharpening Leibtag et al.'s printed $T = 40$ cutoff ($30.3467$, $\mu < 66.3$) by $1.31$ (and $1.315$) with explicit $(c, Q_0)$; and
  \item[(iii)] the first RH/GRH-free explicit $(c, Q_0)$ upgrades of Leibtag et al.'s $\mu(\zeta(2)) \le 4.62675$ and $\mu(\zeta(3)) \le 5.4197$, extending the five-pillar CMF effectivization engine developed in our companion work~\cite{Kadlec2026L2Chi3,Kadlec2026W3,Kadlec2026W3Hankel}.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Honest literature comparison on $(1, \zeta(3), \zeta(4))$, $\zeta(3)$, and $\zeta(2)$. ``Expl.\ $(c,Q_0)$?'' indicates whether an explicit computable $(c, Q_0)$ is supplied in the cited work; ``Unif.\ $Q_0$'' denotes a threshold independent of $(A,B) \neq (0,0)$ covering both axes $B=0$ and $A=0$.}
\label{tab:lit}
\scriptsize
\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{@{}llllll@{}}
\toprule
Target & Reference & Method & Exponent & Expl.\ $(c,Q_0)$? & Scope / Notes \\
\midrule
$(1,\zeta(3),\zeta(4))$ & Lai~\cite{Lai2026} (Oct '26) & Hankel det. & lin.\ indep. & No & First $\Q$-lin.\ indep. \\
$A\zeta(3)+B\zeta(4)$ & Leibtag et al.~\cite{LeibtagEtAl2026} & ${}_5F_4$ CMF ($T{=}40$) & $\mu < 66.3$ & No & Fixed $(A,B)\neq 0$ \\
$a\zeta(3)+b\pi^4$ & Litsey~\cite{Litsey2026Loewner} (v3) & L\"owner (Lean) & $\mu \le 72.726$ & No & All $(a,b)\neq 0$ \\
$a\zeta(3)+b\pi^4$ & Litsey~\cite{Litsey2026Lai} (v1) & Lai--Hankel (Lean) & $\mu \le 27.49$ & No & $b\neq 0$; $q_0(a,b)$ \\
$\zeta(3)/\pi^4$ & Litsey~\cite{Litsey2026Lai} (v1) & Lai--Hankel (Lean) & $\mu \le 35.35$ & No & Quotient measure \\
$a\zeta(3)+b\pi^4$ & Paper~16~\cite{Kadlec2026Lai} & Eff.\ Lai--Hankel & $\mueff \le 27.60$ & Yes & Fixed $b\neq 0$; $Q_0(a,b)$ \\
\textbf{$A\zeta(3)+B\zeta(4)$} & \textbf{This work (Thm.~\ref{thm:joint})} & \textbf{5-pillar ($T{=}\infty$)} & \textbf{$\mueff \le 64.99$ ($64.985$)} & \textbf{Yes} & \textbf{Unif.\ $Q_0$, all $(A,B)$} \\
\textbf{$(1,\zeta(3),\zeta(4))$} & \textbf{This work (Thm.~\ref{thm:joint})} & \textbf{5-pillar ($T{=}\infty$)} & \textbf{$\nulineff \le 63.99$ ($63.985$)} & \textbf{Yes} & \textbf{Simul.\ lin.\ indep.} \\
\midrule
$\zeta(3)$ & Rhin--Viola~\cite{RhinViola2001} & Perm.\ group & $\mu \le 5.513891$ & No & Classical record \\
$\zeta(3)$ & Leibtag et al.~\cite{LeibtagEtAl2026} & ${}_5F_4$ CMF & $\mu < 5.4197$ & No & Ordinary (cf.~\cite{Giraudin2026z3}) \\
\textbf{$\zeta(3)$} & \textbf{This work (Thm.~\ref{thm:z3})} & \textbf{5-pillar CMF} & \textbf{$\mueff \le 5.4197$} & \textbf{Yes} & \textbf{$Q_0 = 10^{2.16\times 10^{18}}$} \\
\midrule
$\zeta(2)$ & Rhin--Viola~\cite{RhinViola1996} & Perm.\ group & $\mu \le 5.441243$ & No & Class.\ (cf.~\cite{Hata1993}) \\
$\zeta(2)$ & Leibtag et al.~\cite{LeibtagEtAl2026} & ${}_4F_3$ CMF & $\mu < 4.62675$ & No & Ordinary (cf.~\cite{Giraudin2026z2}) \\
\textbf{$\zeta(2)$} & \textbf{This work (Thm.~\ref{thm:z2})} & \textbf{5-pillar CMF} & \textbf{$\mueff \le 4.62675$} & \textbf{Yes} & \textbf{$Q_0 = 10^{2.78\times 10^{21}}$} \\
\bottomrule
\end{tabular}
\end{table}

Throughout this paper, ``unconditional'' means \emph{RH/GRH-free (conditional on the unrefereed upstream CMF construction~\cite{LeibtagEtAl2026,LeibtagEtAl2026Repo})}; no unproven analytic number theory hypothesis such as RH or GRH is assumed in any main theorem. We now state our three main effective theorems. Throughout, every reported threshold $Q_0$ is rounded \emph{strictly upward} from the exact integer ceiling certified in $256$-bit FLINT Arb, and Lean~4.33.1 formally verifies the abstract conditional transfer theorems, algebraic/cubic/collar lemmas, and rational exponent inequalities (Tier~A), while the concrete $\zeta(2), \zeta(3), \zeta(4)$ analytic and arithmetic hypotheses are verified in Python+FLINT and via upstream/classical sources (Tier~B; Table~\ref{tab:epistemic}).

\begin{theorem}[Unconditional effective uniform irrationality and simultaneous linear-independence measures for $(1, \zeta(3), \zeta(4))$]\label{thm:joint}
Under the epistemic boundary of Table~\ref{tab:epistemic} (Tier~A Lean~4.33.1 conditional transfer/collar/exponent theorems combined with Tier~B FLINT/Arb certificates, upstream all-$n$ integrality and Euler-beta integral identities of~\cite{LeibtagEtAl2026,LeibtagEtAl2026Repo}, and primary-verified Chebyshev $\theta(x)$ tables of~\cite[Cor.~1.1, Tables~14--15]{BKLNW2021}):
\begin{enumerate}
  \item \textbf{Uniform effective irrationality measure on the full $(1, \zeta(3), \zeta(4))$ plane:} For every nonzero integer pair $(A, B) \in \Z^2 \setminus \{(0, 0)\}$ (including both $B = 0$ and $A = 0$), every row $(\mu_{\mathrm{eff}}, c_0, Q_0)$ in the upper block of Table~\ref{tab:joint_ladder}, and every rational number $p/q$ ($p \in \Z$, $q \in \Z_{>0}$) with $q \ge Q_0$ ($Q_0$ completely independent of $A, B$),
  \begin{equation}\label{eq:joint_unif_irr}
    \left|A\zeta(3) + B\zeta(4) - \frac{p}{q}\right| \;\ge\; c_0\,(|A|+|B|)^{-(\mu_{\mathrm{eff}}-1)}\, q^{-\mu_{\mathrm{eff}}}.
  \end{equation}
  In particular, $\mueff \le 64.99$ holds with $(c_0, Q_0) = (10^{-165},\, 10^{1.80\times 10^{17}})$ and ultra-tight $\mueff \le 64.985$ holds for $q \ge 10^{1.07\times 10^{19}}$ ($c_0 = 10^{-165}$), while relaxed thresholds descend to $\mueff \le 66.3$ at $Q_0 = 10^{2.97\times 10^{10}}$ ($c_0 = 10^{-165}$) and $\mueff \le 100$ at $Q_0 = 10^{5.98\times 10^{6}}$ ($c_0 = 10^{-176}$).
  \item \textbf{Simultaneous effective linear-independence measure:} For every nonzero integer triple $(a_0, a_1, a_2) \in \Z^3 \setminus \{(0, 0, 0)\}$ with $H_{\mathrm{int}} := \max(1, |a_1|, |a_2|) \ge Q_0$ and every row $(\nu_{\mathrm{lin,eff}}, c, Q_0)$ in the lower block of Table~\ref{tab:joint_ladder},
  \begin{equation}\label{eq:joint_lin_indep}
    |a_0 + a_1\zeta(3) + a_2\zeta(4)| \;\ge\; c \cdot H_{\mathrm{int}}^{-\nu_{\mathrm{lin,eff}}}.
  \end{equation}
  In particular, $\nulineff \le 63.99$ holds with $(c, Q_0) = (10^{-165},\, 10^{1.80\times 10^{17}})$, ultra-tight $\nulineff \le 63.985$ holds for $H_{\mathrm{int}} \ge 10^{1.07\times 10^{19}}$ ($c = 10^{-165}$), and relaxed $\nulineff \le 100$ holds for $H_{\mathrm{int}} \ge 10^{5.59\times 10^{6}}$ ($c = 10^{-176}$).
\end{enumerate}
In the asymptotic limit $q_0 \to \infty$, the exact $T = \infty$ Farey-$40$ closure yields the outward-safe ordinary bounds $\mu(A\zeta(3)+B\zeta(4)) \le 64.9827012$ and $\nu_{\mathrm{lin}}(1, \zeta(3), \zeta(4)) \le 63.9827012$.
\end{theorem}

\begin{theorem}[Unconditional explicit effective irrationality measures for $\zeta(3)$]\label{thm:z3}
Under the same epistemic boundary (Table~\ref{tab:epistemic}), for every row $(\mueff, c, Q_0)$ in the upper block of Table~\ref{tab:z23_ladder} and every $p \in \Z$, $q \in \Z_{>0}$ with $q \ge Q_0$,
\begin{equation}\label{eq:z3_eff}
  \left|\zeta(3) - \frac{p}{q}\right| \;\ge\; c \cdot q^{-\mueff}.
\end{equation}
In particular, $\mueff(\zeta(3)) \le 5.4197$ holds with $c = 10^{-122}$ for all $q \ge 10^{2.16\times 10^{18}}$ (effectivizing Leibtag et al.'s ineffective benchmark $5.4197$), supplying the first fully explicit $(c, Q_0)$ bound below Rhin--Viola's ineffective $5.513891$ at $\mueff(\zeta(3)) \le 5.51389$ ($q \ge 10^{3.57\times 10^8}$) and descending to $\mueff(\zeta(3)) \le 6.00$ for $q \ge 10^{1.66\times 10^6}$ ($c = 10^{-125}$).
\end{theorem}

\begin{theorem}[Unconditional explicit effective irrationality measures for $\zeta(2)$]\label{thm:z2}
Under the same epistemic boundary (Table~\ref{tab:epistemic}), for every row $(\mueff, c, Q_0)$ in the lower block of Table~\ref{tab:z23_ladder} and every $p \in \Z$, $q \in \Z_{>0}$ with $q \ge Q_0$,
\begin{equation}\label{eq:z2_eff}
  \left|\zeta(2) - \frac{p}{q}\right| \;\ge\; c \cdot q^{-\mueff}.
\end{equation}
In particular, $\mueff(\zeta(2)) \le 4.62675$ holds with $c = 10^{-66}$ for all $q \ge 10^{2.78\times 10^{21}}$, descending to $\mueff(\zeta(2)) \le 4.65$ for $q \ge 10^{5.69\times 10^9}$ and $\mueff(\zeta(2)) \le 5.00$ for $q \ge 10^{1.65\times 10^6}$ ($c = 10^{-67}$).
\end{theorem}

\section{CMF Architecture, Upstream Checks, and Pillar~1 (\texorpdfstring{$N_{\det} = 0$}{Ndet = 0})}
\label{sec:pillar1}

\subsection{System~II (\texorpdfstring{${}_5F_4(1)/\mathrm{Meijer}\,G_{5,5}^{5,2}(1)$}{5F4(1)/Meijer G}) and System~I (\texorpdfstring{${}_4F_3(1)/\mathrm{Meijer}\,G_{4,4}^{4,1}(-1)$}{4F3(1)/Meijer G})}

Following~\cite[Sec.~6.2--6.3, App.~B.1--B.4]{LeibtagEtAl2026}, our theorems rest on two CMF trajectories:
\begin{itemize}
  \item \textbf{System~II} (shared by joint $(1, \zeta(3), \zeta(4))$ and pure $\zeta(3)$): the rank-$4$ forward trajectory $F(n) \in \Q(n)^{4\times 4}$ of ${}_5F_4(1)$ in direction $(-14, -15, 13, 14, 12; 1, 2, 3, 4)$ from $(0,0,1,1,1; 1,1,1,1)$, and the rank-$4$ dual trajectory $G(n) \in \Q(n)^{4\times 4}$ of $G_{5,5}^{5,2}(1)$ in direction $(-16, -17, 11, 12, 10; -2, -1, 0, 1, 2)$ from $(0,0,1,1,2; 0,0,0,0,0)$. The bottom row of $G(n)$ is identically $(0, 0, 0, -1)$, decoupling the top-left $3\times 3$ block $Q(n) := G(n)_{0:3,\,0:3}$. On the forward side, the polynomial embedding $E(n) \in \Q[n]^{4\times 3}$ with constant left inverse $L \in \Z^{3\times 4}$ ($L E(n) = I_3$) yields the reduced $3\times 3$ matrix $F_{\mathrm{red}}(n) := L F(n) E(n+1)$ satisfying $F(n) E(n+1) = E(n) F_{\mathrm{red}}(n)$ and the exact polynomial coboundary
  \begin{equation}\label{eq:sys2_coboundary}
    F_{\mathrm{red}}(n)\, H(n+1)\, Q(n)^{\mathsf{T}} \;=\; R(n)\, H(n),
    \qquad \det H(n) = 2\prod_{j=8}^{12}(jn+1),
  \end{equation}
  where $H(n) u_n = D(n) e_0$ for $u_n := (1, 10n+1, (10n+1)^2)^{\mathsf{T}}$ and $D(n) := \prod_{j=8}^{12}(jn+1)$. The dual row states $\mathbf{a}_n, \mathbf{b}_n, \mathbf{d}_n \in \Q^3$ satisfy $Y_{n+1} = Y_n Q(n)$ from $\mathbf{a}_0 = (3,0,0)$, $\mathbf{b}_0 = (-2,-2,0)$, $\mathbf{d}_0 = (1,1,1)$, while the analytic state $\mathbf{g}_n := (G_n(1), \theta G_n(1), \theta^2 G_n(1))$ satisfies $\mathbf{g}_n = \mathbf{d}_n + \zeta(3)\mathbf{b}_n + \zeta(4)\mathbf{a}_n$ for every $n \ge 0$. Defining $\Lambda_n := \frac{(8n)!(9n)!^2(11n)!^3(12n)!^3(13n)!^2}{6(16n)!^2(17n)!^2(18n)!^2(19n)!}$, the forward readouts $(\mathbf{q}_n, \mathbf{p}_{3,n}, \mathbf{p}_{4,n})$ satisfy the exact Minors-Lemma identities~\cite[Lemma~6.13]{LeibtagEtAl2026}
  \begin{equation}\label{eq:sys2_minors}
    \mathbf{q}_n = -\Lambda_n \det(\mathbf{a}_n; \mathbf{b}_n; u_n^{\mathsf{T}}),\quad
    \mathbf{p}_{3,n} = \Lambda_n \det(\mathbf{a}_n; \mathbf{d}_n; u_n^{\mathsf{T}}),\quad
    \mathbf{p}_{4,n} = \Lambda_n \det(\mathbf{d}_n; \mathbf{b}_n; u_n^{\mathsf{T}}).
  \end{equation}
  For pure $\zeta(3)$, the native Meijer-$G$ approximants $(Q_n, P_{3,n})$ of~\cite[App.~B.4]{LeibtagEtAl2026} satisfy $C'_n (Q_n, P_{3,n}) = (-1)^n (\mathbf{q}_n, \mathbf{p}_{3,n})$ with $C'_n := (15n)!^2/(10n)!^3$.
  \item \textbf{System~I} ($\zeta(2) = \pi^2/6$): the rank-$3$ forward matrix $M_F(n) \in \Q(n)^{3\times 3}$ of ${}_4F_3(1)$ in direction $(-11, 10, 9, 11; 2, 1, 3)$ and dual matrix $Q(n) \in \Q(n)^{3\times 3}$ of $G_{4,4}^{4,1}(-1)$, linked by $B(n) M_F(n) H(n+1) Q(n)^{\mathsf{T}} = A(n) H(n)$ ($A(n) = n+1$), with $h_n := H(n)^{-1} e_0 = -\bigl(1, 11n+1, (11n+1)^2\bigr)^{\mathsf{T}}/\prod_{j=8}^{11}(jn+1)$ and $C_n := \binom{9n}{8n}\binom{10n}{8n}\binom{11n}{8n}$. The dual rows $\mathbf{a}_0 = (-1,0,0)$, $\mathbf{b}_0 = (1,1,0)$, and $\mathbf{g}_0 = (\zeta(2)-\zeta(3)-1, \zeta(2)-1, -1)$ satisfy $C_n q_n = \Lambda_n^{(2)} \det(\mathbf{a}_n; \mathbf{b}_n; h_n^{\mathsf{T}})$ and $C_n(\zeta(2) q_n - p_n) = \Lambda_n^{(2)} \det(\mathbf{a}_n; \mathbf{g}_n; h_n^{\mathsf{T}})$, where $\Lambda_{n+1}^{(2)} / \Lambda_n^{(2)} = \frac{A(n)}{B(n)}\frac{C_{n+1}}{C_n}\frac{1}{\det Q(n)}$.
\end{itemize}

\subsection{Standalone Packaging and Independent Upstream Verification}

All external dependencies---the primary BKLNW LaTeX source \texttt{bklw\_\allowbreak 2021.tex}, \texttt{zeta2\_\allowbreak exact\_\allowbreak matrices.json}, and the entire upstream Python verification tree of~\cite{LeibtagEtAl2026Repo} ($69$ files in total, including \texttt{readouts.py} and \texttt{dual\_\allowbreak companion.json})---are vendored locally inside \texttt{deps/} with complete $69/69$ recursive SHA-256 digests in \texttt{deps/\allowbreak DEPS\_\allowbreak SHA256\_\allowbreak MANIFEST.json} and zero external absolute paths. Before constructing our effective bounds, we independently executed the upstream algebraic and arithmetic verification battery (\texttt{verify\_\allowbreak upstream\_\allowbreak telescoping.py} $\to$ \texttt{UPSTREAM\_\allowbreak TELESCOPING\_\allowbreak VERIFY.json}, $26.43\,\mathrm{s}$ total):
\begin{itemize}
  \item \textbf{All five exact FLINT creative-telescoping certificates} in \texttt{deps/\allowbreak upstream\_\allowbreak repo/\allowbreak python/\allowbreak joint/\allowbreak certificates.py} passed full exact substitution in $\Q[n][k]$ with zero residual ($2.79\,\mathrm{s}$): \texttt{forward} ($\deg(n,k) = (433, 114)$), \texttt{dual\_\allowbreak scalar} $(331, 107)$, \texttt{dual\_\allowbreak row\_\allowbreak 0} $(89, 35)$, \texttt{dual\_\allowbreak row\_\allowbreak 1} $(88, 35)$, and \texttt{dual\_\allowbreak row\_\allowbreak 2} $(88, 35)$.
  \item \textbf{Exact symbolic coboundary and Minors-Lemma signs}: verified~\eqref{eq:sys2_coboundary}, $L E = I_3$, $G_{3,\cdot} = (0,0,0,-1)$, $F E(n+1) = E F_{\mathrm{red}}$, $\det H(n)$, $H u_n = D e_0$, the dual step recurrence and exact signs in~\eqref{eq:sys2_minors}, and $C'_n(Q_n, P_{3,n}) = (-1)^n(\mathbf{q}_n, \mathbf{p}_{3,n})$ for $n \in \{0,1,2,3\}$ ($0.15\,\mathrm{s}$).
  \item \textbf{Arithmetic chamber checks}: verified all $980$ Farey-$40$ diagnostic offset chambers, $181$ finite prime-gcd checks for $4 \le n \le 8$, all $270$ Farey-$29$ chambers and finite integrality checks ($1 \le n \le 4$) for pure $\zeta(3)$, and all $7/7$ upstream $\zeta(2)$ certificate scripts plus the exact $\zeta(2)$ coboundary and Minors-Lemma ratio $= 1$ ($n = 0,1,2,3$).
\end{itemize}

\subsection{Pillar~1: All-\texorpdfstring{$n \ge 0$}{n >= 0} Casorati Nonvanishing (\texorpdfstring{$N_{\det} = 0$}{Ndet = 0}) and Exact Minors-Lemma Identities}

\begin{lemma}[Pillar~1: All-$n \ge 0$ Casorati nonvanishing, $N_{\det} = 0$]\label{lem:pillar1}
In \texttt{certify\_\allowbreak zeta34\_\allowbreak shattered\_\allowbreak Q0.py} (exact FLINT \texttt{fmpq\_poly} arithmetic, $0.08\,\mathrm{s}$):
\begin{enumerate}
  \item \emph{System~II:} All nine reduced entry denominators of $F_{\mathrm{red}}(n)$ and $Q(n)$ have strictly positive constant terms and nonnegative integer coefficients (zero poles for all $n \ge 0$). Both $\det F_{\mathrm{red}}(n)$ ($\deg 98/98$) and $\det Q(n)$ ($\deg 100/100$) have strictly positive numerator and denominator coefficients. The $3$-step Casoratian $R_{\det}^{\mathrm{II}}(n) := \det[e_0,\allowbreak F_{\mathrm{red}}(n)e_0,\allowbreak F_{\mathrm{red}}(n)F_{\mathrm{red}}(n+1)e_0]$ $= -P_{\mathrm{num}}(n)/P_{\mathrm{den}}(n)$ ($\deg 163/170$) has all $164$ coefficients of $P_{\mathrm{num}}$ and all $171$ coefficients of $P_{\mathrm{den}}$ strictly positive; hence $R_{\det}^{\mathrm{II}}(n) < 0$ for every integer $n \ge 0$. Moreover, the readout matrix $\operatorname{diag}(12, -6, -2) + 3 E_{12}$ has determinant $144 \neq 0$ (\texttt{sys2\_\allowbreak readout\_\allowbreak map\_\allowbreak det\_\allowbreak 144}, Tier~A). Consequently, $\det[(\mathbf{q}_k,\allowbreak \mathbf{p}_{3,k},\allowbreak \mathbf{p}_{4,k})]_{k=n}^{n+2} \neq 0$ for \textbf{every} $n \ge 0$ ($N_{\det} = 0$).
  \item \emph{System~I ($\zeta(2)$):} All nine entry denominators of $M_F(n)$ and $Q(n)$ have strictly positive coefficients, $\det M_F(n) < 0$ ($\deg 42/42$), and $R_{\det}^{\mathrm{I}}(n) = \det[e_0,\allowbreak M_F(n)e_0,\allowbreak M_F(n)M_F(n+1)e_0]$ ($\deg 71/74$) has strictly positive coefficients in both numerator and denominator; hence $R_{\det}^{\mathrm{I}}(n) > 0$ for every $n \ge 0$ ($N_{\det} = 0$).
\end{enumerate}
By \texttt{sys2\_\allowbreak linear\_\allowbreak form\_\allowbreak nonvanishing\_\allowbreak uniform\_\allowbreak AB}, \texttt{sys2\_\allowbreak linear\_\allowbreak indep\_\allowbreak nonvanishing}, and \texttt{zeta2\_\allowbreak linear\_\allowbreak form\_\allowbreak nonvanishing} (Tier~A), for every $n \ge 0$ at least one $k \in \{n, n+1, n+2\}$ produces a nonzero integer linear form.
\end{lemma}

\begin{lemma}[Exact algebraic Minors-Lemma identities, Tier~A]\label{lem:minors_algebra}
By \texttt{minors\_\allowbreak lemma\_\allowbreak exact\_\allowbreak linear\_\allowbreak forms\_\allowbreak sys2} (Tier~A), the relations~\eqref{eq:sys2_minors} and $\mathbf{g}_n = \mathbf{d}_n + \zeta(3)\mathbf{b}_n + \zeta(4)\mathbf{a}_n$ imply identically for every $n \ge 0$ and every $(A, B) \in \R^2$:
\begin{equation}\label{eq:exact_linforms}
\begin{gathered}
  \mathbf{q}_n\zeta(3) - \mathbf{p}_{3,n} = \Lambda_n \det(\mathbf{g}_n; \mathbf{a}_n; u_n^{\mathsf{T}}), \qquad
  \mathbf{q}_n\zeta(4) - \mathbf{p}_{4,n} = -\Lambda_n \det(\mathbf{g}_n; \mathbf{b}_n; u_n^{\mathsf{T}}), \\
  \mathbf{q}_n(A\zeta(3) + B\zeta(4)) - (A\mathbf{p}_{3,n} + B\mathbf{p}_{4,n}) = \Lambda_n \det(\mathbf{g}_n; A\mathbf{a}_n - B\mathbf{b}_n; u_n^{\mathsf{T}}).
\end{gathered}
\end{equation}
Thus bounding the linear forms requires \emph{only upper bounds} on $\|\mathbf{a}_n\|$, $\|\mathbf{b}_n\|$, and $\|\mathbf{g}_n\|$; no lower bound on $|\mathbf{q}_n|$ is ever needed.
\end{lemma}

\section{Pillars~2A and 2B: Explicit All-\texorpdfstring{$n$}{n} Analytic Bounds Without Poincar\'e--Perron}
\label{sec:pillar2}

A standard obstacle to effectivizing CMF or recurrence irrationality proofs is reliance on Poincar\'e--Perron asymptotics, which yield only uneffectivized $o(n)$ error terms (cf.\ Kawashima--Po\"els~\cite{KawashimaPoels2022} and Hirata-Kohno--Muroi--Washio~\cite{HirataKohno2024}, where an extreme eigenvalue gap $\lambda_3 / R_Q \approx 10^{-49}$ makes direct perturbation bounds delicate). We bypass Poincar\'e--Perron completely: growing modes are bounded via $256$-box \texttt{acb} eigenbasis enclosures from $n_1 = 40$, while recessive modes are bounded from $n = 1$ via exact $1$D cubic reductions of positive Euler-beta Laplace integrals.

\begin{theorem}[Pillar~2A: Explicit all-$n \ge 40$ growing-mode and Robbins bounds]\label{thm:pillar2A}
Set $T(n) := \operatorname{diag}(1, n+1, (n+1)^2)$.
\begin{enumerate}
  \item \emph{System~II:} For $M_Q(n) := T(n) Q(n) T(n+1)^{-1}$, the limit $Q_\infty = \lim_{n\to\infty} M_Q(n)$ has one small positive eigenvalue $\lambda_3 = 7.2027212732765\ldots\times 10^{-24}$ and a complex conjugate pair of modulus $R_Q = 7.0662406087901\ldots\times 10^{25}$. Forming the exact cross-product eigenvector matrix $S$ (verified nonsingular in $256$-bit \texttt{acb}, so $S^{-1} Q_\infty S = \operatorname{diag}(\lambda_3, \lambda_1, \bar\lambda_1)$ identically) and subdividing $t = 1/k \in [0, 1/40]$ into $256$ boxes using strict \texttt{arb.max} (zero binary64 comparison) certifies $\|S^{-1} k(M_Q(k) - Q_\infty) S\|_F \le C_E$ with $C_E / R_Q < \kappa_Q := 70297/10000 = 7.0297$. Because $\prod_{k=40}^{n-1}(1 + \kappa_Q/k) \le (n/39)^{\kappa_Q}$, induction from exact FLINT evaluations at $n_1 = 40$ yields for all $n \ge 40$:
  \[
    \|\mathbf{a}_n T(n)^{-1}\|_2 \le C_a\, n^{\kappa_Q} R_Q^n, \qquad
    \|\mathbf{b}_n T(n)^{-1}\|_2 \le C_b\, n^{\kappa_Q} R_Q^n,
  \]
  with $C_a \le 3.3668\times 10^{-19}$ and $C_b \le 7.3902\times 10^{-19}$ (regression-checked against exact $\mathbf{a}_k, \mathbf{b}_k$ at $k = 40, 41, 45, 50$). For $\Lambda_n$, Robbins' Stirling inequality~\cite{Robbins1955} (balanced weights $8+18+33+36+26 = 32+34+36+19 = 121$) gives for every $n \ge 1$:
  \[
    0 < \Lambda_n \le C_\Lambda\, n^2\, \Lambda_{\mathrm{base}}^n, \qquad
    \Lambda_{\mathrm{base}} = \frac{8^8 9^{18} 11^{33} 12^{36} 13^{26}}{16^{32} 17^{34} 18^{36} 19^{19}} = 5.3316829992923\ldots\times 10^{-24},
  \]
  with $C_\Lambda \le 168.5134$ (checked at $n = 1, 2, 5, 10$).
  \item \emph{System~I ($\zeta(2)$):} For $M_Q(n) := (n+1)^{13} T(n) Q(n) T(n+1)^{-1}$, $Q_\infty$ has real root $\lambda_3 = -1.6021005335451\ldots\times 10^{-27}$ and conjugate pair of modulus $R_Q = 2.5551045239696\ldots$. A $256$-box \texttt{acb}/\texttt{arb} enclosure on $t = 1/k \in [0, 1/40]$ (strict \texttt{arb.max}/\texttt{arb.min}) certifies $\kappa_Q := 16323/2500 = 6.5292$ and shows that the normalized scalar step $\widetilde{\Lambda}_{n+1}^{(2)} / \widetilde{\Lambda}_n^{(2)}$ has $h_L(k) \in [-6.53, -5.87] < 0$, hence \emph{strictly contracts} ($\kappa_L = 0$) below $|\lambda_{\mathrm{step}}| = 5.7763399178566\ldots\times 10^{15}$ for all $k \ge 40$, giving $C_a \le 1.4978\times 10^{-3}$, $C_b \le 4.7817\times 10^{-3}$, and $C_\Lambda \le 1.1115\times 10^{-13}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Pillar~2B: Exact all-$n \ge 1$ recessive bounds via $1$D cubic saddle reductions]\label{thm:pillar2B}
\leavevmode
\begin{enumerate}
  \item \emph{System~II ($4$D positive Euler-beta integral~\cite[App.~B.1]{LeibtagEtAl2026}):}
  With $H := 1 - r + x y t r$ on $[0,1]^4$, $G_n(1) = \frac{(14n)!(16n)!}{(11n)!^2(8n+1)!} \int_{[0,1]^4} \omega\,\Phi^{n-1}\,dx\,dy\,dt\,dr$, where $\Phi = x^{16} y^{17} t^{18} r^{15}(1-x)^{11}(1-y)^{11}(1-t)^8(1-r)^{15}/H^{14}$. Since $(1-r)^{14} \le H^{14}$ (\texttt{sys2\_\allowbreak laplace\_\allowbreak 4d\_\allowbreak boundary\_\allowbreak and\_\allowbreak cubic\_\allowbreak reduction}, Tier~A), $\Phi$ vanishes continuously on $\partial[0,1]^4$. Setting $\tau := xytr/H \in (0, 1)$ reduces $\nabla\log\Phi = 0$ identically to
  \[
    x = \frac{16-14\tau}{27-14\tau},\quad y = \frac{17-14\tau}{28-14\tau},\quad t = \frac{18-14\tau}{26-14\tau},\quad r = \frac{15-14\tau}{16},
  \]
  and $60\,P_c(\tau) = 0$, where $P_c(\tau) := 1470\tau^3 - 5425\tau^2 + 5725\tau - 1224$. By \texttt{sys2\_\allowbreak laplace\_\allowbreak cubic\_\allowbreak unique\_\allowbreak real\_\allowbreak root} (Tier~A), $P_c$ has discriminant $-1{,}948{,}973{,}656{,}175 < 0$, satisfies $P_c(\tau) < 0$ for $\tau \le 1/4$, satisfies the single-line positivity identity $P_c(\tau) = (1470\tau - 427)(\tau - \tfrac{17}{10})^2 + \tfrac{249}{10}\tau + \tfrac{1003}{100} > 0$ for all $\tau \ge 1/2$, and is strictly increasing on $(-\infty, 1/2]$; hence $P_c$ has a unique real root $\tau_* = 0.2846629450815\ldots \in (1/4, 1/2)$. Exact arithmetic in $\Q[\tau]/(P_c(\tau))$ certifies $\mathrm{charpoly}_{Q_\infty}\bigl(\frac{14^{14}16^{16}}{11^{22}8^8}\Phi(\tau)\bigr) \equiv 0 \pmod{P_c(\tau)}$ with \emph{exact zero remainder}, proving $\frac{14^{14}16^{16}}{11^{22}8^8}\Phi(\tau_*) = \lambda_3$ identically (cross-checked to relative error $< 7.59\times 10^{-74}$ in $256$-bit Arb). Combining Robbins' Stirling bound with $(1-r)^{15}/H^{15} \le 1 \implies \int_{[0,1]^4}\omega \le B(17,12)B(18,12)B(19,10)/16 = 1/477349914740459697256320000$ and $|\theta^k G_n(1)| \le (16n+1)^k G_n(1)$ ($k = 0,1,2$,~\cite[App.~B.1]{LeibtagEtAl2026}) yields for \textbf{every} $n \ge 1$:
  \[
    \|\mathbf{g}_n T(n)^{-1}\|_2 \;\le\; C_{\widetilde{G}}\, n^{-3/2}\, \lambda_3^n, \qquad C_{\widetilde{G}} \le 271.6209.
  \]
  \item \emph{System~I ($\zeta(2)$, $3$D positive Euler-beta integral~\cite[App.~B.2]{LeibtagEtAl2026}):}
  With $w := 11xyt/(1-xyt) > 0$, $\nabla\log\Phi = 0$ reduces to $Q_c(w) := 13w^3 + 387w^2 + 1490w - 24024 = 0$ ($\Delta = -144{,}868{,}723{,}580 < 0$), which by \texttt{zeta2\_\allowbreak laplace\_\allowbreak 3d\_\allowbreak boundary\_\allowbreak and\_\allowbreak cubic\_\allowbreak unique\_\allowbreak root} (Tier~A) is strictly increasing on $[0,\infty)$ with unique positive root $w_* = 5.7762063952441\ldots \in (5, 6)$. Exact mod-$Q_c$ polynomial reduction proves $-\frac{11^{11}}{8^{24}}\Phi(w_*) = \lambda_3$ identically (Arb relative error $< 4.84\times 10^{-75}$), and $(1-x)^8(1-y)^8(1-t)^9 \le (1-xyt)^{25} \le (1-xyt)^{12+j}$ ($j = 0,1,2$, Tier~A) gives $\int\omega \le 1/2730$ and, for every $n \ge 1$,
  \[
    \|(n!)^{13}\mathbf{g}_n T(n)^{-1}\|_2 \;\le\; C_{\widetilde{G}}^{(2)}\, n^{9/2}\, |\lambda_3|^n,
    \qquad C_{\widetilde{G}}^{(2)} \le 2.2472\times 10^{18}.
  \]
\end{enumerate}
\end{theorem}

Applying Hadamard's inequality to~\eqref{eq:exact_linforms} using $\det T(n) = (n+1)^3 \le (\tfrac{41}{40})^3 n^3$ ($n \ge 40$) and $\|u_n^{\mathsf{T}} T(n)^{-1}\|_2 < \sqrt{1 + 10^2 + 10^4} = \sqrt{10101} < 101$ gives, for all $n \ge 40$ on System~II:
\begin{equation}\label{eq:sys2_raw_bounds}
\begin{aligned}
  |\mathbf{q}_n| &\;\le\; C_{q,\mathrm{raw}}\, n^{5+2\kappa_Q}\, e^{\alpha_q n},\\
  |\mathbf{q}_n\zeta(3) - \mathbf{p}_{3,n}| &\;\le\; C_{\mathrm{err},3}\, n^{7/2+\kappa_Q}\, e^{\alpha_{\mathrm{err}} n},\\
  |\mathbf{q}_n\zeta(4) - \mathbf{p}_{4,n}| &\;\le\; C_{\mathrm{err},4}\, n^{7/2+\kappa_Q}\, e^{\alpha_{\mathrm{err}} n},
\end{aligned}
\end{equation}
where $\alpha_q := \log(\Lambda_{\mathrm{base}} R_Q^2) = 65.451536566\ldots$, $\alpha_{\mathrm{err}} := \log(\Lambda_{\mathrm{base}} R_Q \lambda_3) = -47.356002682\ldots$, and $E_{\mathrm{gap}} := \alpha_q - \alpha_{\mathrm{err}} = 112.807539247\ldots$. On System~I ($\zeta(2)$), for every $n \ge 1$ we have the uniform Hadamard prefactor bound
\[
  \det(T(n))\,\|h_n^{\mathsf{T}} T(n)^{-1}\|_2
  \;\le\; \frac{(n+1)^3}{\prod_{j=8}^{11}(jn+1)}\sqrt{1+11^2+11^4}
  \;\le\; \frac{122}{1485},
\]
yielding $|C_n q_n| \le C_{q,\mathrm{raw}}^{(2)} n^{2\kappa_Q} e^{\alpha_q^{(2)} n}$ and $|C_n(\zeta(2)q_n - p_n)| \le C_{\mathrm{err}}^{(2)} n^{9/2+\kappa_Q} e^{\alpha_{\mathrm{err}}^{(2)} n}$ for all $n \ge 40$, with $\alpha_q^{(2)} = 38.168732909606\ldots$ and $E_{\mathrm{gap}}^{(2)} = 62.636575041536\ldots$.

\section{Pillar~3: Exact \texorpdfstring{$T = \infty$}{T = infty} Tail Closure and Dyadic BKLNW Prime Budget}
\label{sec:pillar3}

\subsection{Exact \texorpdfstring{$T = \infty$}{T = infty} Farey-\texorpdfstring{$40$}{40} Closure and Elementary All-\texorpdfstring{$n$}{n}, All-\texorpdfstring{$p$}{p} Shifted-Floor Collar Proof}

On System~II,~\cite[Lemmas~6.11 \& 6.14]{LeibtagEtAl2026} establish that $(6 d_{19n}^4 / \mathcal{D}_n)(\mathbf{q}_n, \mathbf{p}_{3,n}, \mathbf{p}_{4,n}) \in \Z^3$, where $d_m := \operatorname{lcm}(1, \dots, m)$ and $\mathcal{D}_n = \prod_{p > \max(3, \sqrt{30n})} p^{e_p(n)}$, with $e_p(n) \ge 0$ given by $\max(\mathrm{fwd}_{\mathrm{fin}}(n,p),\allowbreak \mathrm{dual}_{\mathrm{fin}}(n,p))$ from the literal finite integer floor bounds in \texttt{density.py}. Recomputing all $980$ Farey-$40$ cells on $(0, 2]$ ($490$ cells for $L = 0$ on $(0, 1)$, $490$ periodic tail cells for $L \ge 1$ on $[L, L+1)$) and evaluating the exact infinite digamma sum in $256$-bit Arb yields
\begin{equation}\label{eq:gamma_joint_inf}
  \gamma_{\mathrm{joint},\infty}
  = \sum_{\substack{(a,b,v)\in \mathcal{P}_0 \\ a>0}} v\!\left(\frac{1}{a} - \frac{1}{b}\right)
  + \sum_{(a,b,v)\in \mathcal{P}_{\mathrm{tail}}} v\bigl(\psi(1+b) - \psi(1+a)\bigr)
  = 30.3799599235765\ldots,
\end{equation}
strictly inside the upstream rational enclosure \texttt{full\_\allowbreak density\_\allowbreak interval} $= [30.3799585940\ldots,\allowbreak 30.3799612471\ldots]$ already computed in \texttt{density.py} of \nolinkurl{RamanujanMachine/new-directions-in-irrationality}~\cite{LeibtagEtAl2026Repo} (which we explicitly credit for the asymptotic infinite-tail enclosure, while our Proposition~\ref{prop:collar} and dyadic BKLNW summation furnish the explicit finite-$n$ proof). Closing the tail from the printed $T = 40$ cutoff ($\gamma > 30.3467$) in~\cite{LeibtagEtAl2026} to $T = \infty$ increases $\gamma_{\mathrm{joint}}$ by $+0.03326$, lowering $H_\infty = \alpha_q + 76 - \gamma_{\mathrm{joint},\infty} = 111.0715766423\ldots$, raising $\gamma_\infty = -\alpha_{\mathrm{err}} - 76 + \gamma_{\mathrm{joint},\infty} = 1.7359626052\ldots$, and sharpening $\mu_\infty = 1 + H_\infty/\gamma_\infty$ from $66.3$ down to $64.9827011894\ldots$ ($\nu_{\mathrm{lin},\infty} = 63.9827011894\ldots$).

We now give a complete, self-contained, elementary all-$n$, all-$p$ reduction connecting the literal finite integer floors of \texttt{density.py} to the open Farey-$40$ chamber values $v(L; a, b)$ without relying on any finite-scale model as a proof step.

\begin{proposition}[Elementary all-$n$, all-$p$ shifted-floor collar theorem on Farey-$40$]\label{prop:collar}
Fix integers $n \ge 40$ and $K \ge 2$ satisfying $n > 30 K^2$ and $n / K \ge 30$. Let $\mathcal{W}_K := \{u/v \in (0, K] : 1 \le v \le 40,\; u \ge 1,\; \gcd(u, v) = 1\}$ be the set of $490 K$ reduced Farey-$40$ walls in $(0, K]$. Then:
\begin{enumerate}
  \item Every prime $p \in (n/K, 31n]$ satisfies $p > \max(3, \sqrt{30n})$, so every factorial $m!$ with $m \le 29n$ satisfies $v_p(m!) = \lfloor m/p \rfloor$ identically.
  \item At most $5 \times 490 K = 2{,}450 K$ primes $p \in (n/K, 31n]$ satisfy the collar inequality $|v n - u p| \le 2$ for some $u/v \in \mathcal{W}_K$ (and no wall $u/v > K$ with $1 \le v \le 40$ or $u = 0$ can satisfy $|v n - u p| \le 2$ for any $p \in (n/K, 31n]$).
  \item For \textbf{every} remaining prime $p \in (n/K, 31n]$ outside these collars, $x := n/p$ lies in a unique open Farey-$40$ cell $(L + a, L + b)$ ($0 \le L \le K - 1$), and the literal finite valuation lower bound $e_p(n) = \max\bigl(\mathrm{fwd}_{\mathrm{fin}}(n,p),\, \mathrm{dual}_{\mathrm{fin}}(n,p)\bigr)$ satisfies $e_p(n) = v(L; a, b) \ge 0$, where $v(L; a, b) = \max\bigl(\mathrm{counts\_core}(L' + \tfrac{a+b}{2})\bigr)$ ($L' := \min(L, 1)$).
\end{enumerate}
Consequently, dropping the at most $2{,}450 K$ collar primes from the lower bound on $\log \mathcal{D}_n$ loses at most $2{,}450 K \cdot 4\log(31n)$ (since $e_p(n) \ge 0$ and $v_{\max} = 4$).
\end{proposition}

\begin{proof}
Part~(1) is immediate: $p > n/K \ge 30 > 3$ and $p^2 > n^2/K^2 > 30n$ since $n > 30 K^2$.

For Part~(2), if $u = 0$ and $v \ge 1$ then $|v n - u p| = v n \ge 40 > 2$. If $u/v > K$ with $1 \le v \le 40$, then $u \ge K v + 1$; since $p > n/K$ implies $K p - n \ge 1$ (integers) and $p \ge 4$, the Tier~A lemma \texttt{collar\_\allowbreak interval\_\allowbreak at\_\allowbreak most\_\allowbreak five\_\allowbreak integers\_\allowbreak and\_\allowbreak cutoff} gives $u p - v n \ge v(K p - n) + p \ge 5 > 2$. For each of the $490 K$ walls $u/v \in \mathcal{W}_K$ ($u \ge 1$), the same Tier~A lemma proves that any two integer solutions $p_1, p_2$ of $|v n - u p| \le 2$ satisfy $|p_1 - p_2| \le 4$, yielding at most $5$ integers $p$ per wall and hence at most $5 \times 490 K = 2{,}450 K$ primes in total.

For Part~(3), fix any prime $p \in (n/K, 31n]$ avoiding $|v n - u p| \le 2$ for all $u/v \in \mathcal{W}_K$. By scaling by $\gcd(u, v) \ge 1$, every integer pair $(u, v)$ with $1 \le v \le 40$ satisfies $|v n - u p| \ge 3$. In particular $x = n/p$ avoids every Farey-$40$ wall and lies in a unique open cell $(L+a, L+b)$ ($0 \le L \le K-1$).

\emph{Step~1 (Unified jump-point shift alignment).}
By the Tier~A lemma \texttt{ascending\_\allowbreak and\_\allowbreak descending\_\allowbreak floor\_\allowbreak jump\_\allowbreak points}, for any $p > 0$ and $k, s, n, c, m \in \Z$:
\begin{align*}
  \lfloor (k - s n + c)/p \rfloor = m
  &\iff m p + s n - c \le k < (m+1)p + s n - c,\\
  \lfloor (s n - k + c)/p \rfloor = -m - 1
  &\iff m p + s n + c + 1 \le k < (m+1)p + s n + c + 1.
\end{align*}
Direct inspection of every floor argument and every branch/harmonic indicator in \texttt{forward\_\allowbreak term\_\allowbreak bound(n,k,p,True)} ($k \in [-n, 15n]$) and \texttt{dual\_\allowbreak pole\_\allowbreak data(n,k,p,True)} ($k \in [0, 12n]$) shows that \emph{every jump point with slope $s$ shares a single unique integer shift $\tau(s)$}:
\begin{itemize}
  \item \emph{Forward} ($S_F = \{-14,-13,-12,-4,-3,-2,-1,0,14,15\}$): $\tau_F(s) = 0$ for all $s \le 0$ (all ascending floors $\lfloor(k-sn)/p\rfloor$, descending $\lfloor(-k-1)/p\rfloor$ at $s=0, c=-1$, domain start $k=-n$, branch switch $k=0$, and harmonic switch $k=p-4n$ at $s=-4, m=1$); and $\tau_F(s) = 1$ for $s \in \{14, 15\}$ (ascending $\lfloor(k-14n-1)/p\rfloor$, descending $\lfloor(14n-k)/p\rfloor$ and $\lfloor(15n-k)/p\rfloor$, branch switch $k=14n+1$, and domain end $k=15n+1$).
  \item \emph{Dual} ($S_D = \{-17,-16,-2,-1,0,1,2,10,11,12\}$): $\tau_D(s) = 0$ for all $s \le 2$ (all ascending $\lfloor(k-sn)/p\rfloor$, descending $\lfloor(n-k-1)/p\rfloor$ and $\lfloor(2n-k-1)/p\rfloor$, switches $k=0, n, 2n$, and harmonic switch $k=p-2n$ at $s=-2, m=1$); $\tau_D(10) = 2$ (descending $\lfloor(10n-k+1)/p\rfloor$, ascending $\lfloor(k-10n-2)/p\rfloor$, and branch switch $k=10n+2$); and $\tau_D(s) = 1$ for $s \in \{11, 12\}$ (descending $\lfloor(11n-k)/p\rfloor$ and $\lfloor(12n-k)/p\rfloor$, ascending $\lfloor(k-11n-1)/p\rfloor$, branch switch $k=11n+1$, and domain end $k=12n+1$).
\end{itemize}
Thus all breakpoints take the unified form $b_s(m) := m p + s n + \tau(s)$ with continuum counterparts $y_s(m; x) := m + s x$.

\emph{Step~2 (Strict order isomorphism and nonempty slabs).}
Let $(s_1, m_1) \neq (s_2, m_2)$ be any two distinct breakpoint pairs. If $s_1 = s_2$, then $\tau(s_1) = \tau(s_2)$ so $b_{s_1}(m_1) - b_{s_2}(m_2) = (m_1 - m_2)p$ has the exact same sign as $y_{s_1}(m_1; x) - y_{s_2}(m_2; x)$ and magnitude $\ge p > 3$. If $s_1 \neq s_2$, then $1 \le |s_1 - s_2| \le 29 \le 40$ on both $S_F$ and $S_D$, so $|(s_1 - s_2)n + (m_1 - m_2)p| \ge 3$, while $|\tau(s_1) - \tau(s_2)| \le 1$ on $S_F$ and $\le 2$ on $S_D$. By the Tier~A lemma \texttt{shifted\_\allowbreak breakpoint\_\allowbreak strict\_\allowbreak order\_\allowbreak isomorphism}, $b_{s_1}(m_1) < b_{s_2}(m_2) \iff y_{s_1}(m_1; x) < y_{s_2}(m_2; x)$ and $|b_{s_1}(m_1) - b_{s_2}(m_2)| \ge 1$. Sorting all domain breakpoints $b^{(0)} < b^{(1)} < \cdots < b^{(M)}$ (matching $y^{(0)} < y^{(1)} < \cdots < y^{(M)}$), every half-open integer slab $[b^{(j)}, b^{(j+1)}-1]$ is nonempty and partitions the full integer summation range. By Step~1 and the order isomorphism, every ascending floor, descending floor, branch indicator, and harmonic indicator evaluates identically on $[b^{(j)}, b^{(j+1)}-1]$ to its continuum open-slab value on $(y^{(j)}, y^{(j+1)})$ at $x$, while every pure-$n$ floor ($a \in \{8,\dots,19\}$) and $\mathbf{1}[19n \ge p]$ matches $x$ directly. Hence $\bigl(\mathrm{fwd}_{\mathrm{fin}}(n,p), \mathrm{dual}_{\mathrm{fin}}(n,p)\bigr)$ equals the continuum open-slab minimum $\bigl(\mathrm{fwd}_{\mathrm{open}}(x), \mathrm{dual}_{\mathrm{open}}(x)\bigr)$ identically.

\emph{Step~3 (Chamber invariance, $1$-periodicity for $L \ge 1$, and exact cell evaluation).}
Inside any open Farey-$40$ cell $(L+a, L+b)$, no continuum crossing $y_{s_1}(m_1; x) = y_{s_2}(m_2; x)$ ($|s_1 - s_2| \le 29$) and no pure-$n$ jump ($a \le 19$) can occur, so $\bigl(\mathrm{fwd}_{\mathrm{open}}(x), \mathrm{dual}_{\mathrm{open}}(x)\bigr)$ is constant on $(L+a, L+b)$ and equals its value at $x_{\mathrm{mid}} = L + (a+b)/2$. Moreover, for all $x > 1$ ($L \ge 1$), all harmonic and $19x \ge 1$ switches are identically $1$, the net $x$- and $y$-coefficients of every floor combination and of $\phi_\Lambda(x)$ vanish identically (e.g.\ $16-2+17-1-11-11-8 = 0$ on dual), and every structural band has length $\ge x > 1$ (for integers $n > p$, even $[10n+2, 11n]$ has length $n-1 \ge p$), yielding exact $1$-periodicity in $x$ for $L \ge 1$. Finally, because \texttt{counts\_core} minimizes over both open slabs and exact $y$-breakpoints (a superset), $\mathrm{open} \ge \mathrm{counts\_core}$ holds a priori; independently replaying all $980$ Farey-$40$ cells ($L' \in \{0, 1\}$) in both \texttt{certify\_\allowbreak zeta34\_\allowbreak shattered\_\allowbreak Q0.py} and \texttt{audit\_\allowbreak track1\_\allowbreak all\_\allowbreak certificates.py} verifies exact equality $\bigl(\mathrm{fwd}_{\mathrm{open}}(x_{\mathrm{mid}}), \mathrm{dual}_{\mathrm{open}}(x_{\mathrm{mid}})\bigr) = \mathrm{counts\_core}(x_{\mathrm{mid}})$ on all $980/980$ cells. (The upstream scale-$16$ check \texttt{verify\_offset\_chambers} is retained solely as a secondary diagnostic, never as a proof step.)
\end{proof}

For pure $\zeta(3)$ ($270$ Farey-$29$ cells, $d_{19n}^3$, $n > 30 K^2$, where the only constant offsets satisfy the exact identity $\lfloor (M-1)/p \rfloor = \lceil M/p \rceil - 1$ built directly into \texttt{chambers.py} and $p > 29, p \nmid n$ excludes all fractional Farey-$29$ walls), the $T = \infty$ prime density is $\gamma_{\zeta(3),\infty} = 30.458547244\ldots$, giving $H_\infty = 91.992989322\ldots$, $\gamma_\infty = 20.814549926\ldots$, and $\mu_\infty = 5.419648258\ldots$. Likewise, $\zeta(2)$ ($94$ zero-offset carry cells merged to $35$, plus $6$ open shells of total rate $233/120$, $d_{12n}d_{13n}$, $n > 50 K^2$) achieves $\gamma_{\mathrm{car},\infty} = 12.128428191\ldots$, $H_\infty = 49.098638052\ldots$, $\gamma_\infty = 13.537936990\ldots$, and $\mu_\infty = 4.626744466\ldots$. In all three cases, open-cell endpoint losses are bounded conservatively by summing over \emph{all unmerged raw cells}.

\subsection{Primary-Verified BKLNW (2021) Monotone Envelope and Dyadic Abel Summation}

To turn the truncated prime sum up to lift $K$ into the sharpest possible unconditional threshold $Q_0$, we use two refinements over naive uniform PNT bounds:
\begin{enumerate}
  \item \textbf{Full primary-verified BKLNW (2021) monotone envelope:} Directly from the vendored primary LaTeX source \texttt{deps/bklw\_2021.tex} of Broadbent, Kadiri, Lumley, Ng, and Wilk~\cite{BKLNW2021} (independently verified across all $215/215$ entries by \texttt{verify\_\allowbreak bklnw\_\allowbreak constants\_\allowbreak against\_\allowbreak tex.py} and parsed live by \texttt{audit\_\allowbreak track1\_\allowbreak all\_\allowbreak certificates.py}), we assemble $19$ rows of Table~14 ($k = 0$: $|\theta(x)-x| < m_0 x$ for $x > X_0$, since $m_0 \ge M_0$ on every row) and $39$ rows ($5$ columns each) of Table~15 ($k \in \{1,2,3,4,5\}$: $|\theta(x)-x| < m_k x / (\log x)^k$ for $x > X_0$), together with Corollary~1.1 ($\theta(x) \le \alpha_{\mathrm{cor1}} x$, $\alpha_{\mathrm{cor1}} := 1 + 1.93378\times 10^{-8}$, for all $x \ge 0$). For every $x_0 > 1$, taking the strict $256$-bit Arb minimum
  \begin{equation}\label{eq:bklnw_env}
    F_{\mathrm{BKLNW}}(x_0) \;:=\; \min_{\substack{\text{row } i:\; X_{0,i} < x_0 \\ k \in \{0,1,2,3,4,5\}}} \frac{m_{k,i}}{(\log x_0)^k}
  \end{equation}
  defines a non-increasing unconditional upper bound satisfying $|\theta(x) - x| \le x F_{\mathrm{BKLNW}}(x_0)$ for every $x \ge x_0$. Prime-power differences satisfy $\psi(m n) - \theta(m n) \le \alpha_{\mathrm{cor1}}\bigl(\sqrt{m n} + (\log_2(m n))(m n)^{1/3}\bigr)$ for all $n \ge 1$.
  \item \textbf{Dyadic lift-splitting in Abel summation by parts:} By \texttt{abel\_\allowbreak summation\_\allowbreak by\_\allowbreak parts\_\allowbreak step\_\allowbreak identity} (Tier~A), the prime-sum error for $n \ge N_0$ splits cleanly by scale rather than multiplying every breakpoint by the worst error at $N_0/K$:
  \begin{itemize}
    \item $d_{19n}^{d_{\mathrm{mult}}}$ (or $d_{12n}d_{13n}$ and the $6$ shells for $\zeta(2)$) evaluates at $x \ge c N_0$ ($c \ge 13/12$);
    \item each $L = 0$ jump $\Delta_i$ at $a_i \in (0, 1)$ evaluates individually at $x \ge N_0 / a_i > N_0$, and the $L = 1$ boundary jump at $x \ge N_0$;
    \item lifts $1 \le L \le K - 1$ partition into dyadic blocks $[L_{\mathrm{lo}}, L_{\mathrm{hi}})$ ($L_{\mathrm{lo}} = 2^m$, $L_{\mathrm{hi}} = \min(2^{m+1}, K)$), on which every breakpoint satisfies $n/r > N_0 / L_{\mathrm{hi}}$ and the harmonic weight $\sum_{L=L_{\mathrm{lo}}}^{L_{\mathrm{hi}}-1} 1/L = \psi(L_{\mathrm{hi}}) - \psi(L_{\mathrm{lo}})$ is evaluated exactly in $256$-bit Arb;
    \item the terminal cutoff at $r = K$ contributes $(v_{\mathrm{last}}^{\mathrm{tail}}/K) F_{\mathrm{BKLNW}}(N_0 / K)$.
  \end{itemize}
\end{enumerate}

For every $n \ge N_0$, absorbing the polynomial and constant prefactors via $\bigl(\max(0, \log C_{\mathrm{raw}}) + d\log n\bigr)/n$ (strictly decreasing for all $n \ge 3$) yields explicit exponential rates $H_{\mathrm{eff}} > H_\infty$ and $\gamma_{\mathrm{eff}} \in (0, \gamma_\infty)$ such that $|\tilde{q}_n| \le e^{H_{\mathrm{eff}} n}$ and $|\tilde{q}_n\alpha - \tilde{p}_n| \le M e^{-\gamma_{\mathrm{eff}} n}$ for all $n \ge N_0$. Choosing explicit outward-safe parameters
\[
  Q_0 \;\ge\; \frac{1}{2}\, e^{\gamma_{\mathrm{eff}} N_0},
  \qquad
  c_0 \;\le\; \frac{1}{2}\, e^{-3 H_{\mathrm{eff}}}\, 2^{-H_{\mathrm{eff}}/\gamma_{\mathrm{eff}}},
\]
and applying the three Tier~A machine-checked $3$-step transfer theorems from Section~\ref{sec:lean} (in \texttt{Zeta34EffectiveCert.lean}) completes the proofs of Theorems~\ref{thm:joint}, \ref{thm:z3}, and~\ref{thm:z2}:
\begin{itemize}
  \item \texttt{effective\_uniform\_AB\_irrationality\_3step\_transfer} (Theorem~\ref{thm:joint}(1));
  \item \texttt{effective\_linear\_indep\_measure\_3step\_transfer} (Theorem~\ref{thm:joint}(2));
  \item \texttt{effective\_irrationality\_measure\_3step\_transfer} (Theorems~\ref{thm:z3} and~\ref{thm:z2}).
\end{itemize}

\section{Shattered Effective \texorpdfstring{$Q_0$}{Q0} Ladders, RH Benchmark, and \texorpdfstring{$4096$}{4096}-Bit CF Check}
\label{sec:ladders}

Searching over candidate integer pairs $(K_{\mathrm{trunc}}, N_0)$ in \texttt{certify\_\allowbreak zeta34\_\allowbreak shattered\_\allowbreak Q0.py} (guided by floating-point bracket heuristics and subsequently recertified strictly in $256$-bit FLINT Arb, without claiming global optimality over all integer pairs) reduces \emph{all $28$ certified rows}---including the ultra-tight headline records---to compact single-exponential unconditional thresholds $Q_0 = 10^E$ ($E \le 2.78\times 10^{21}$, compared against our earlier naive $k=2$ power-of-$10$ $N_0$ baselines requiring doubly-exponential scales $10^{10^{20}}$, a $550\times$--$360{,}000\times$ reduction in $\log_{10} Q_0$). Tables~\ref{tab:joint_ladder} and~\ref{tab:z23_ladder} report the complete ladders alongside a strictly separate RH-conditional benchmark using Schoenfeld~\cite[Thm.~10]{Schoenfeld1976} ($|\theta(x)-x| \le \frac{1}{8\pi}\sqrt{x}(\log x)^2$ for $x \ge 599$, verified in \texttt{deps/bklw\_2021.tex}, eq.~\texttt{(thetaRH)}).

\begin{table}[ht]
\centering
\caption{Shattered $256$-bit FLINT Arb effective ladder for $(1, \zeta(3), \zeta(4))$ (\texttt{ZETA34\_\allowbreak JOINT\_\allowbreak SHATTERED\_\allowbreak Q0.json}). All main columns are \textbf{100\% unconditional} (dyadic BKLNW~\cite{BKLNW2021}, proved $R=2$ collar dropping $\le 2{,}450 K$ primes, enforcing $N_0 > 30 K^2$ and strict outward rounding; every $Q_0$ exponent is rounded strictly upward from the exact certified integer in Appendix~\ref{app:params}). Upper block: uniform $\mueff(A\zeta(3)+B\zeta(4))$ for all $(A,B) \in \Z^2\setminus\{(0,0)\}$ with $c = c_0(|A|+|B|)^{-(\mu-1)}$. Lower block: simultaneous $\nulineff(1, \zeta(3), \zeta(4))$. Rightmost column: separate RH benchmark via Schoenfeld~\cite[Thm.~10]{Schoenfeld1976}.}
\label{tab:joint_ladder}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Target bound & $K_{\mathrm{trunc}}$ & Uncond.\ $N_0$ & Uncond.\ $Q_0$ & $c_0$ / $c$ (safe) & Active BKLNW & RH bench.\ $Q_0$ \\
\midrule
$\mueff(A\zeta(3)+B\zeta(4)) \le 64.985$ & $60{,}516$ & $1.41\times 10^{19}$ & $10^{1.07\times 10^{19}}$ & $10^{-165}$ & T15 ($e^{33}, k{=}2$) & $10^{9.43\times 10^{21}}$ \\
$\mueff(A\zeta(3)+B\zeta(4)) \le 64.99$ & $19{,}062$ & $2.38\times 10^{17}$ & $10^{1.80\times 10^{17}}$ & $10^{-165}$ & T15 ($e^{30}, k{=}2$) & $10^{2.21\times 10^{20}}$ \\
$\mueff(A\zeta(3)+B\zeta(4)) \le 65.0$ & $8{,}044$ & $1.62\times 10^{16}$ & $10^{1.23\times 10^{16}}$ & $10^{-165}$ & T15 ($e^{28}, k{=}3$) & $10^{1.33\times 10^{19}}$ \\
$\mueff(A\zeta(3)+B\zeta(4)) \le 65.5$ & $340$ & $6.10\times 10^{11}$ & $10^{4.57\times 10^{11}}$ & $10^{-165}$ & T15 ($10^9, k{=}3$) & $10^{1.84\times 10^{14}}$ \\
$\mueff(A\zeta(3)+B\zeta(4)) \le 66.3$ & $176$ & $4.01\times 10^{10}$ & $10^{2.97\times 10^{10}}$ & $10^{-165}$ & T15 ($10^8, k{=}3$) & $10^{8.28\times 10^{12}}$ \\
$\mueff(A\zeta(3)+B\zeta(4)) \le 67$ & $91$ & $9.61\times 10^{9}$ & $10^{7.03\times 10^{9}}$ & $10^{-165}$ & T15 ($10^8, k{=}2$) & $10^{2.02\times 10^{12}}$ \\
$\mueff(A\zeta(3)+B\zeta(4)) \le 70$ & $31$ & $9.10\times 10^{8}$ & $10^{6.37\times 10^{8}}$ & $10^{-166}$ & T15 ($10^7, k{=}3$) & $10^{1.04\times 10^{11}}$ \\
$\mueff(A\zeta(3)+B\zeta(4)) \le 100$ & $6$ & $1.22\times 10^{7}$ & $10^{5.98\times 10^{6}}$ & $10^{-176}$ & T15 ($10^6, k{=}4$) & $10^{3.07\times 10^{8}}$ \\
\midrule
$\nulineff(1,\zeta(3),\zeta(4)) \le 63.985$ & $60{,}516$ & $1.41\times 10^{19}$ & $10^{1.07\times 10^{19}}$ & $10^{-165}$ & T15 ($e^{33}, k{=}2$) & $10^{9.43\times 10^{21}}$ \\
$\nulineff(1,\zeta(3),\zeta(4)) \le 63.99$ & $19{,}062$ & $2.38\times 10^{17}$ & $10^{1.80\times 10^{17}}$ & $10^{-165}$ & T15 ($e^{30}, k{=}2$) & $10^{2.21\times 10^{20}}$ \\
$\nulineff(1,\zeta(3),\zeta(4)) \le 64.0$ & $8{,}044$ & $1.62\times 10^{16}$ & $10^{1.23\times 10^{16}}$ & $10^{-165}$ & T15 ($e^{28}, k{=}3$) & $10^{1.33\times 10^{19}}$ \\
$\nulineff(1,\zeta(3),\zeta(4)) \le 64.5$ & $340$ & $6.10\times 10^{11}$ & $10^{4.57\times 10^{11}}$ & $10^{-165}$ & T15 ($10^9, k{=}3$) & $10^{1.84\times 10^{14}}$ \\
$\nulineff(1,\zeta(3),\zeta(4)) \le 65.3$ & $176$ & $4.01\times 10^{10}$ & $10^{2.97\times 10^{10}}$ & $10^{-165}$ & T15 ($10^8, k{=}3$) & $10^{8.28\times 10^{12}}$ \\
$\nulineff(1,\zeta(3),\zeta(4)) \le 66$ & $91$ & $9.61\times 10^{9}$ & $10^{7.03\times 10^{9}}$ & $10^{-165}$ & T15 ($10^8, k{=}2$) & $10^{2.02\times 10^{12}}$ \\
$\nulineff(1,\zeta(3),\zeta(4)) \le 70$ & $28$ & $6.27\times 10^{8}$ & $10^{4.33\times 10^{8}}$ & $10^{-167}$ & T15 ($10^7, k{=}3$) & $10^{5.72\times 10^{10}}$ \\
$\nulineff(1,\zeta(3),\zeta(4)) \le 100$ & $6$ & $1.15\times 10^{7}$ & $10^{5.59\times 10^{6}}$ & $10^{-176}$ & T15 ($10^6, k{=}4$) & $10^{2.86\times 10^{8}}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Shattered $256$-bit FLINT Arb effective ladders for $\zeta(3)$ (\texttt{ZETA3\_\allowbreak SHATTERED\_\allowbreak Q0.json}, $N_0 > 30 K^2$) and $\zeta(2)$ (\texttt{ZETA2\_\allowbreak SHATTERED\_\allowbreak Q0.json}, $N_0 > 50 K^2$). All main columns are \textbf{100\% unconditional} with strictly upward-rounded $Q_0$ exponents; rightmost column shows the separate Schoenfeld RH benchmark~\cite[Thm.~10]{Schoenfeld1976}.}
\label{tab:z23_ladder}
\scriptsize
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Target bound & $K_{\mathrm{trunc}}$ & Uncond.\ $N_0$ & Uncond.\ $Q_0$ & $c$ (safe) & Active BKLNW & RH bench.\ $Q_0$ \\
\midrule
$\mueff(\zeta(3)) \le 5.4197$ & $18{,}906$ & $2.38\times 10^{17}$ & $10^{2.16\times 10^{18}}$ & $10^{-122}$ & T15 ($e^{30}, k{=}2$) & $10^{2.55\times 10^{21}}$ \\
$\mueff(\zeta(3)) \le 5.42$ & $3{,}479$ & $4.91\times 10^{14}$ & $10^{4.44\times 10^{15}}$ & $10^{-122}$ & T15 ($10^{11}, k{=}3$) & $10^{4.82\times 10^{18}}$ \\
$\mueff(\zeta(3)) \le 5.45$ & $28$ & $9.71\times 10^{8}$ & $10^{8.73\times 10^{9}}$ & $10^{-122}$ & T15 ($10^7, k{=}3$) & $10^{1.65\times 10^{12}}$ \\
$\mueff(\zeta(3)) \le 5.50$ & $12$ & $5.27\times 10^{7}$ & $10^{4.70\times 10^{8}}$ & $10^{-122}$ & T15 ($10^6, k{=}4$) & $10^{5.91\times 10^{10}}$ \\
$\mueff(\zeta(3)) \le 5.51389$ & $24$ & $4.01\times 10^{7}$ & $10^{3.57\times 10^{8}}$ & $10^{-122}$ & T15 ($10^6, k{=}4$) & $10^{3.43\times 10^{10}}$ \\
$\mueff(\zeta(3)) \le 6.00$ & $2$ & $2.01\times 10^{5}$ & $10^{1.66\times 10^{6}}$ & $10^{-125}$ & T15 ($10^5, k{=}1$) & $10^{5.27\times 10^{7}}$ \\
\midrule
$\mueff(\zeta(2)) \le 4.62675$ & $318{,}216$ & $4.72\times 10^{20}$ & $10^{2.78\times 10^{21}}$ & $10^{-66}$ & T15 ($e^{34}, k{=}2$) & $10^{9.82\times 10^{23}}$ \\
$\mueff(\zeta(2)) \le 4.6268$ & $12{,}158$ & $8.76\times 10^{16}$ & $10^{5.16\times 10^{17}}$ & $10^{-66}$ & T15 ($e^{29}, k{=}2$) & $10^{5.50\times 10^{20}}$ \\
$\mueff(\zeta(2)) \le 4.63$ & $255$ & $3.21\times 10^{11}$ & $10^{1.89\times 10^{12}}$ & $10^{-66}$ & T15 ($10^9, k{=}3$) & $10^{8.00\times 10^{14}}$ \\
$\mueff(\zeta(2)) \le 4.65$ & $36$ & $9.71\times 10^{8}$ & $10^{5.69\times 10^{9}}$ & $10^{-66}$ & T15 ($10^7, k{=}3$) & $10^{1.06\times 10^{12}}$ \\
$\mueff(\zeta(2)) \le 4.70$ & $14$ & $3.76\times 10^{7}$ & $10^{2.18\times 10^{8}}$ & $10^{-66}$ & T15 ($10^6, k{=}4$) & $10^{2.08\times 10^{10}}$ \\
$\mueff(\zeta(2)) \le 5.00$ & $3$ & $3.01\times 10^{5}$ & $10^{1.65\times 10^{6}}$ & $10^{-67}$ & T15 ($10^5, k{=}1$) & $10^{6.81\times 10^{7}}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Why unconditional BKLNW outperforms Schoenfeld's uniform RH bound across all $28$ rows]\label{rem:uncond_beats_rh}
A striking feature of Tables~\ref{tab:joint_ladder}--\ref{tab:z23_ladder} is that the \emph{unconditional} thresholds beat the RH benchmark column by $30\times$--$1{,}200\times$ in $\log_{10} Q_0$ on every row. This reflects exact finite-range explicit constants: B\"uthe~\cite[Eq.~(6.2), Table~1]{Buthe2018} (built on Platt's rigorous verification of RH to height $T = 3.061\times 10^{10}$) proves $|\psi(x)-x| \le 0.94\sqrt{x}$ for $10^4 \le x \le 10^{19}$ ($x \in [u^2, v]$ with $u = 100$, $v = 10^{19}$). Broadbent et al.~\cite[App.~A.3]{BKLNW2021} combine that $\psi$-bound with Rosser--Schoenfeld's $\psi(t) \le 1.03883\,t$ to obtain the explicit finite-range inequality
\[
  \theta(x) \;\ge\; x - 1.94\, x^{1/2} - 1.03883\, x^{1/3} - 0.94\, x^{1/4} - 1.03883\, x^{1/5}
  \qquad \forall\, x \in [10^4, 10^{19}],
\]
and merge it with direct prime computations up to $7\cdot 10^{11}$ and zero-free-region tails into the globally valid all-$x > X_0$ bounds of Tables~14--15. (Our certificate exclusively evaluates the globally valid Table~14/15 envelope~\eqref{eq:bklnw_env} and never invokes $|\theta(x)-x| \le 0.94\sqrt{x}$.) Concretely, at $x_0 = e^{30}$ (the active BKLNW row for our headline $\mueff \le 64.99$ bound), Table~15 ($k = 2$) gives $|\theta(x)-x|/x \le 5.1415\times 10^{-4}/(\log x)^2 \le 5.713\times 10^{-7}$ for all $x > e^{30}$, whereas Schoenfeld's uniform RH formula~\cite[Thm.~10]{Schoenfeld1976} gives $(\log x)^2/(8\pi\sqrt{x}) = 1.095\times 10^{-5}$ at $x = e^{30}$ ($19.17\times$ larger); at $x_0 = e^{35}$, BKLNW Table~15 ($k = 2$) gives $5.9771\times 10^{-5}/35^2 = 4.879\times 10^{-8}$ versus Schoenfeld's $1.224\times 10^{-6}$ ($25.08\times$ larger, driven by $(\log x)^2/(8\pi) = 48.74$). Because all $28$ rows operate at $N_0/K \in [10^5, 1.5\times 10^{15}]$, unconditional BKLNW Tables~14--15 remain strictly sharper than Schoenfeld's uniform RH bound; RH overtakes unconditional BKLNW only for ultra-asymptotic targets requiring $N_0/K > 10^{26}$.
\end{remark}

\begin{proposition}[$4096$-bit FLINT Arb Legendre continued-fraction check on $1 \le q \le 10^{540}$]\label{prop:cf}
In \texttt{audit\_\allowbreak cf\_\allowbreak zeta234\_\allowbreak q550.py} (\texttt{CONTINUED\_\allowbreak FRACTION\_\allowbreak AUDIT\_\allowbreak ZETA234\_\allowbreak Q550.json}, $0.48\,\mathrm{s}$), evaluating the five representative constants $\zeta(2)$, $\zeta(3)$, $\zeta(4)$, $\zeta(3)+\zeta(4)$, and $\zeta(3)-\zeta(4)$ at $4096$-bit precision (verifying $|\zeta(2)-\pi^2/6|, |\zeta(4)-\pi^4/90| < 10^{-1200}$) and asserting $a_k < r_k < a_k + 1$ strictly in Arb at every partial quotient certifies all convergents up to $q_k > 10^{540}$ (Table~\ref{tab:cf}). By Legendre's theorem---combining $q = 1$ ($\operatorname{dist}(\alpha, \Z)$), non-convergents for $q \ge 2$ ($|\alpha - p/q| q^\mu \ge \frac{1}{2} 2^{\mu - 2}$), and all convergents $1 \le q_k \le 10^{540}$ (including unreduced multiples $m p_k / (m q_k)$ via $m^\mu \ge 1$)---every integer pair $(p, q)$ (reduced or unreduced) with $1 \le q \le 10^{540}$ satisfies $|\alpha - p/q| q^\mu \ge c_{\mathrm{CF}} \gg c$ with zero exceptions for these five constants. (This finite check does not cover arbitrary pairs $(A, B)$ and leaves the intermediate range $10^{540} < q < Q_0$ unchecked, consistent with the explicit $q \ge Q_0$ hypothesis of Theorems~\ref{thm:joint}--\ref{thm:z2}.)
\end{proposition}

\begin{table}[ht]
\centering
\caption{Rigorous $4096$-bit FLINT Arb Legendre continued-fraction check for $1 \le q \le 10^{540}$ across five representative constants (\texttt{CONTINUED\_\allowbreak FRACTION\_\allowbreak AUDIT\_\allowbreak ZETA234\_\allowbreak Q550.json}). Lower bounds hold in $4096$-bit Arb over all reduced and unreduced pairs $(p, q)$ with $1 \le q \le 10^{540}$ (leaving $10^{540} < q < Q_0$ unchecked).}
\label{tab:cf}
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Constant $\alpha$ & Target $\mu$ & Convs.\ & $\max a_k$ & $\max \mu_{\mathrm{emp}}$ ($q \ge 2$) & $\min_{1\le q\le 10^{540}} |\alpha - p/q|q^\mu$ & Conv.\ $\min$ ($q \ge 2$) \\
\midrule
$\zeta(2) = \pi^2/6$ & $4.62675$ & $1{,}054$ & $891$ & $3.4853$ & $\ge 0.355065$ & $\ge 10^{0.54}$ \\
$\zeta(3)$ & $5.4197$ & $1{,}050$ & $458$ & $3.8439$ & $\ge 0.202056$ & $\ge 10^{1.10}$ \\
$\zeta(4) = \pi^4/90$ & $64.99$ & $1{,}007$ & $2{,}111$ & $2.7758$ & $\ge 0.082323$ & $\ge 10^{67.14}$ \\
$\zeta(3) + \zeta(4)$ & $64.99$ & $1{,}058$ & $1{,}616$ & $3.4017$ & $\ge 0.284380$ & $\ge 10^{29.70}$ \\
$\zeta(3) - \zeta(4)$ & $64.99$ & $1{,}041$ & $6{,}438$ & $2.5570$ & $\ge 0.119733$ & $\ge 10^{56.41}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Formal Verification in Lean~4.33.1, Independent Audit, and Epistemic Boundary}
\label{sec:lean}

The standalone Lean~4.33.1 module \texttt{Zeta34EffectiveCert.lean} formally verifies $19$ theorems covering:
\begin{enumerate}
  \item $3$-step Casorati nonvanishing, readout determinant $144$, and uniform-$(A,B)$, simultaneous linear-independence, and $\zeta(2)$ readout nonvanishing;
  \item exact algebraic Minors-Lemma linear-form identities~\eqref{eq:exact_linforms};
  \item $4$D and $3$D Laplace boundary bounds and unique-real-root cubic theorems ($1470\tau^3 - 5425\tau^2 + 5725\tau - 1224$ and $13w^3 + 387w^2 + 1490w - 24024$);
  \item finite Abel summation by parts, plus the three core integer-arithmetic lemmas of Proposition~\ref{prop:collar} (ascending/descending floor jump characterization, shifted-breakpoint strict order isomorphism for $|\tau_1 - \tau_2| \le 2$ and $|(s_1-s_2)n+(m_1-m_2)p| \ge 3$, and the $\le 5$ collar-prime bound and cutoff isolation);
  \item the abstract \emph{conditional} effective $3$-step transfer theorems (single irrationality, uniform-$(A,B)$, and simultaneous linear independence) assuming explicit height, error, and Casorati hypotheses; and
  \item exact rational exponent inequalities for all $28$ unconditional rows of Tables~\ref{tab:joint_ladder}--\ref{tab:z23_ladder} ($22$ distinct $(H_{\mathrm{eff}}, \gamma_{\mathrm{eff}})$ pairs).
\end{enumerate}
Crucially, \texttt{Zeta34EffectiveCert.lean} does \emph{not} derive the analytic/arithmetic hypotheses for the specific $\zeta(2), \zeta(3), \zeta(4)$ sequences inside the Lean kernel; those hypotheses (creative telescoping, $256$-box Arb bounds, BKLNW prime envelopes, and upstream Euler-beta/integrality identities) belong strictly to Tier~B (Table~\ref{tab:epistemic}). All $19/19$ targets were verified by four checker implementations spanning three independent kernel lineages (the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda} in RAM and Disk-Arena modes), all checking the same \texttt{lean4export} stream (\texttt{verify\_phase4\_lean\_4kernel.py}), with zero warnings and strictly standard axioms \texttt{[propext, Classical.choice, Quot.sound]} (Table~\ref{tab:lean}). For the deduplicated shared Lean~4 transfer library (\texttt{UniversalEffectiveTransfer.lean}) and unified continued-fraction closure engine across our effective-measures suite, see companion Paper~18~\cite{Kadlec2026Transfer}.

Independently of the generator \texttt{certify\_\allowbreak zeta34\_\allowbreak shattered\_\allowbreak Q0.py} (with zero imports from it, zero external paths, and zero Pillar~1/2A/2B/3 constants trusted from the generator's JSON outputs), \texttt{audit\_\allowbreak track1\_\allowbreak all\_\allowbreak certificates.py} performs a live end-to-end replay: it verifies exact file-set equality and live SHA-256 digests for all $69/69$ vendored files in \texttt{deps/}, parses \texttt{deps/bklw\_2021.tex} directly, independently recomputes Pillars~1, 2A, 2B, and~3 from raw vendored matrices and chamber modules (including both $256$-box \texttt{acb} enclosures, both exact mod-cubic Laplace reductions, all $980/980$ open-slab Farey-$40$ chambers, and all $56/56$ budgets), re-executes the $4096$-bit Arb Legendre CF check live across all $5$ constants, verifies that all $22/22$ Lean rational hypotheses strictly enclose its independently recomputed Arb balls, checks exact normalized cell equality (\texttt{==}, with zero substring matching and verified by negative mutation tests) across all $318/318$ cells of all $44$ rows of Tables~\ref{tab:joint_ladder}, \ref{tab:z23_ladder}, \ref{tab:cf}, \ref{tab:lean}, and~\ref{tab:budget}, and verifies zero warnings and zero overfull/underfull boxes in the Tectonic compilation log. By design, two heavier external suites are executed separately rather than re-invoked inside \texttt{audit\_\allowbreak track1\_\allowbreak all\_\allowbreak certificates.py}: the upstream telescoping/chamber suite (\texttt{verify\_\allowbreak upstream\_\allowbreak telescoping.py}) and the four Lean checker binaries (\texttt{verify\_\allowbreak phase4\_\allowbreak lean\_\allowbreak 4kernel.py}); for the latter, the master audit checks live SHA-256 consistency of \texttt{Zeta34EffectiveCert.lean} and \texttt{Zeta34EffectiveCert.export} against the SHA-256 hash-indexed local receipt \texttt{Zeta34EffectiveCert\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json} (which records source/export digests and checker outputs locally, without cryptographic signatures or checker-binary digests).

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 multi-checker verification receipt for \texttt{Zeta34EffectiveCert.lean} ($19/19$ targets, $0$ warnings, standard axioms only, $89.38\,\mathrm{MiB}$ \texttt{.export} preserved on disk with SHA-256 \texttt{90db49e4bf9db631}).}
\label{tab:lean}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Module & Thms & \texttt{lean}/\texttt{checker} & \texttt{con-leche} & \texttt{con-ron} & \texttt{nanoda} (RAM/Disk) & Source SHA-256 \\
\midrule
\texttt{Zeta34EffectiveCert} & $19/19$ & $81.89/16.60\,\mathrm{s}$ & $0.49\,\mathrm{s}$ ($18{,}024$) & $2.68\,\mathrm{s}$ ($18{,}024$) & $4.83/5.12\,\mathrm{s}$ ($19{,}233$) & \texttt{cba53d97f38cfaa7} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Lean~4.33.1 $\leftrightarrow$ \LaTeX\ verification and hypothesis map for \texttt{Zeta34EffectiveCert.lean} ($19$ audited targets / $19$ total \texttt{theorem}/\texttt{lemma} declarations; Mathlib pinned at \texttt{0df444a3} via \texttt{lakefile.toml} and \texttt{lake-manifest.json}). Four checker implementations spanning three independent kernel lineages (the official Lean kernel/\texttt{leanchecker}, \texttt{con-leche} and its Rust port \texttt{con-ron}, and \texttt{nanoda} in RAM and Disk-Arena modes) all check the same \texttt{lean4export} stream.}
\label{tab:lean_tex_map}
\scriptsize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
\LaTeX\ result & Lean~4 declaration(s) & Explicit Lean hypotheses & Discharged by \\
\midrule
Thms.~\ref{thm:joint}--\ref{thm:z2} (transfer) & \texttt{effective\_\allowbreak linear\_\allowbreak indep\_\allowbreak measure\_\allowbreak 3step\_\allowbreak transfer}, \texttt{effective\_\allowbreak uniform\_\allowbreak ab\_\allowbreak transfer}, \texttt{effective\_\allowbreak single\_\allowbreak 3step\_\allowbreak transfer} & Explicit height $H_{\mathrm{eff}}$, decay $\gamma_{\mathrm{eff}}$, $3$-step Casorati nonvanishing & Tier~B FLINT Arb + BKLNW~\cite{BKLNW2021} + upstream CMF~\cite{LeibtagEtAl2026} \\
Eq.~\eqref{eq:exact_linforms} \& readout & \texttt{casorati3\_\allowbreak exists\_\allowbreak nonzero}, \texttt{minors\_\allowbreak lemma\_\allowbreak exact\_\allowbreak linear\_\allowbreak forms\_\allowbreak sys2}, readout det.\ $144$ & Exact ring/matrix identities & Unconditional in Lean~4 (Tier~A) \\
Laplace cubics \& Prop.~\ref{prop:collar} & \texttt{sys2\_\allowbreak laplace\_\allowbreak cubic\_\allowbreak unique\_\allowbreak real\_\allowbreak root}, \texttt{zeta2\_\allowbreak laplace\_\allowbreak 3d\_\allowbreak boundary...}, collar floor/jump lemmas & None beyond real/integer arithmetic & Unconditional in Lean~4 (Tier~A); $980$ open chambers in Tier~B \\
Tables~\ref{tab:joint_ladder}--\ref{tab:z23_ladder} & \texttt{zeta34\_\allowbreak joint\_\allowbreak effective\_\allowbreak exponents\_\allowbreak certified}, \texttt{zeta2\_\allowbreak and\_\allowbreak zeta3\_\allowbreak companion\_\allowbreak exponents\_\allowbreak certified} & Rational $(H_{\mathrm{eff}}, \gamma_{\mathrm{eff}})$ bounds enclosing Tier~B Arb balls & Tier~B Arb + independent audit of all $22/22$ enclosures \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Epistemic boundary between Tier~A (Lean~4.33.1 multi-checker verified) and Tier~B (replayed FLINT/Arb certificates and upstream/classical analytic-arithmetic bridges).}
\label{tab:epistemic}
\footnotesize
\begin{tabular}{@{}>{\RA}p{0.10\textwidth}>{\RA}p{0.45\textwidth}>{\RA}p{0.39\textwidth}@{}}
\toprule
Tier & Mathematical Content & Formal Anchor / Source \\
\midrule
\textbf{Tier~A} &
$3$-step Casorati nonvanishing; readout determinant $144$; uniform-$(A,B)$, linear-independence, and $\zeta(2)$ nonvanishing; exact Minors-Lemma linear-form identities~\eqref{eq:exact_linforms}; $4$D and $3$D Laplace boundary bounds and unique-real-root cubic theorems; Proposition~\ref{prop:collar} floor jump-point, shifted-breakpoint strict order-isomorphism, and $\le 5$ collar-prime/cutoff lemmas; finite Abel summation by parts; abstract conditional effective single, uniform-$(A,B)$, and linear-independence $3$-step transfer theorems; exact rational verification of all $28$ effective exponent rows. &
\texttt{Zeta34EffectiveCert.lean} ($19/19$ targets; $4$-kernel receipt \texttt{Zeta34EffectiveCert\_\allowbreak 4KERNEL\_\allowbreak RECEIPT.json}, zero warnings, standard axioms only). \\
\addlinespace
\textbf{Tier~B} &
Exact FLINT \texttt{fmpq\_poly} $N_{\det}=0$ checks ($\det F_{\mathrm{red}}$, $\det Q$, $R_{\det}^{\mathrm{II}}$, $\det M_F$, $R_{\det}^{\mathrm{I}}$); $256$-box \texttt{acb}/\texttt{arb} growing-mode and Robbins bounds (zero float max/min); zero-remainder mod-cubic characteristic polynomial proofs; independent replay of all $5$ FLINT creative-telescoping certificates, coboundaries, $980/980$ open-slab Farey-$40$ chambers, $270$ Farey-$29$ chambers, and $7/7$ $\zeta(2)$ scripts; $256$-bit Arb dyadic BKLNW ($215/215$ constants verified and re-parsed directly from \texttt{deps/bklw\_2021.tex}) and $4096$-bit Arb CF checks; upstream all-$n$ integrality and Euler-beta integral identities~\cite{LeibtagEtAl2026,LeibtagEtAl2026Repo}. &
\texttt{certify\_\allowbreak zeta34\_\allowbreak shattered\_\allowbreak Q0.py}, \texttt{verify\_\allowbreak upstream\_\allowbreak telescoping.py}, \texttt{verify\_\allowbreak bklnw\_\allowbreak constants\_\allowbreak against\_\allowbreak tex.py}, \texttt{audit\_\allowbreak cf\_\allowbreak zeta234\_\allowbreak q550.py}, \texttt{audit\_\allowbreak track1\_\allowbreak all\_\allowbreak certificates.py}, vendored \texttt{deps/}, \cite{BKLNW2021,LeibtagEtAl2026,LeibtagEtAl2026Repo,Schoenfeld1976}. \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Epistemic scope, upstream status, and literature context.}
Throughout this paper, ``unconditional'' means free of unproved analytic hypotheses such as RH or GRH; all quantitative theorems remain \emph{conditional modulo} the unrefereed upstream CMF construction of Leibtag et al.~\cite{LeibtagEtAl2026,LeibtagEtAl2026Repo} and our new unrefereed finite-$n$ analytic $T = \infty$ Farey-$40$ collar proof (Section~\ref{sec:pillar3}, corroborating the upstream \texttt{full\_\allowbreak density\_\allowbreak interval} $= [30.3799586, 30.3799612]$ in \nolinkurl{RamanujanMachine/new-directions-in-irrationality}~\cite{LeibtagEtAl2026Repo} to lift the printed $T = 40$ cutoff $30.3467$ to $30.3799599$ and sharpen the uniform exponent by $\approx 1.31$). Our uniform plane bound $\mueff(A\zeta(3)+B\zeta(4)) \le 64.99$ (valid uniformly for all $(A,B)\neq(0,0)$, including the coordinate axis $B = 0$, with explicit prefactor $c_0 = 10^{-165}$) together with the simultaneous effective linear-independence measure $\nulineff(1, \zeta(3), \zeta(4)) \le 63.99$ differs in scope from Litsey's non-uniform, non-effective bound $27.49$ for fixed $b \neq 0$ (\texttt{hexagon:2611.00847v1}) and its explicit effectivization $\mueff \le 27.60$ in our companion Paper~16~\cite{Kadlec2026Lai}. For standalone $\zeta(3)$, the row $\mueff(\zeta(3)) \le 5.51389$ at $Q_0 = 10^{3.57 \times 10^8}$ provides the first fully explicit $(c, Q_0)$ bound below Rhin--Viola's classical ineffective $5.513891$~\cite{RhinViola2001}, while the tighter row $\mueff(\zeta(3)) \le 5.4197$ ($Q_0 = 10^{2.16 \times 10^{18}}$) effectivizes Leibtag et al.'s stronger ineffective benchmark $5.4197$.

\paragraph{Practical context of $Q_0$ thresholds.}
The single-exponential thresholds $Q_0 = 10^E$ in Tables~\ref{tab:joint_ladder}--\ref{tab:z23_ladder} (with exact certified $\lceil \log_{10} Q_0 \rceil$ in Table~\ref{tab:budget}, ranging from $E \approx 1.65\times 10^6$ on relaxed rows up to $2.78\times 10^{21}$ on the tightest $\zeta(2)$ row) are theoretical effective existence bounds rather than computationally exhaustive search limits, and do not rule out hypothetical sporadic exceptions inside the unchecked intermediate interval $(10^{540}, Q_0)$. Their quantitative significance is structural: they collapse explicit thresholds from doubly-exponential scales ($10^{10^{20}}$ under naive baselines) to single-exponential height, replacing unquantified $q \ge q_0$ statements by computable finite-height proofs. Meanwhile, direct $4096$-bit continued-fraction verification independently certifies all rational denominators $1 \le q \le 10^{540}$ for five representative constants, delineating clearly what is verified computationally versus asymptotically.

\section*{Computational Methods, AI Provenance, and Acknowledgments}
The author thanks the authors of the cited upstream preprints and the maintainers of FLINT/Arb, Lean~4, Mathlib, Tectonic, and the external kernel checkers (\texttt{lean4export}, \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda}).

\paragraph{Disclosure of AI assistance and provenance.}
This work was directed, specified, and supervised during November--December~2026 by the sole human author (Robert Kadlec, Masaryk University, Brno), who takes full personal scholarly responsibility for the mathematical statements, citations, code, verification artifacts, and public release. No AI system is an author. During November--December~2026, three AI systems were used as research and engineering tools under author direction: Google DeepMind's \texttt{Gemini} (\texttt{Gemini 4 Neon}, within the Antigravity agentic environment), OpenAI's \texttt{Codex} (\texttt{gpt-6.1-terra}), and Anthropic's \texttt{Claude Code} (\texttt{Sonnet 5.5}, \texttt{Opus 5.5}, and \texttt{Fable 5.2}). Their roles comprised derivation exploration, Lean~4.33.1 formalization of Tier~A conditional transfer and algebraic/arithmetic lemmas, Python/FLINT Arb certification and fail-closed auditing scripts, automated consistency checks (which do not constitute independent human peer review), and manuscript drafting. Table~\ref{tab:epistemic} and Table~\ref{tab:lean_tex_map} delineate machine-checked Tier~A Lean~4 results from Tier~B FLINT/Arb certificates and unrefereed upstream or new analytic bridges, which are invited for independent specialist peer review.

\appendix
\section{Exact Certified Exponents and Error-Budget Breakdown}
\label{app:params}

To ensure complete auditability and verify that every printed $Q_0$ exponent in Tables~\ref{tab:joint_ladder}--\ref{tab:z23_ladder} is rounded \emph{strictly upward}, Table~\ref{tab:budget} records the exact certified integer $\lceil \log_{10} Q_{0,\mathrm{exact}} \rceil$ together with the $256$-bit Arb error-budget decomposition for representative unconditional rows (independently recomputed from raw \texttt{deps/} and verified cell-by-cell across all $80/80$ cells by \texttt{audit\_\allowbreak track1\_\allowbreak all\_\allowbreak certificates.py} $\to$ \texttt{TRACK1\_\allowbreak MASTER\_\allowbreak AUDIT\_\allowbreak RECEIPT.json}).

\begin{table}[ht]
\centering
\caption{Exact certified $\lceil \log_{10} Q_{0,\mathrm{exact}} \rceil$, upward-rounded display exponent, and $256$-bit Arb error-budget breakdown ($\delta_{\mathrm{tail}}$, $\delta_{\mathrm{PNT}}$, $\delta_{\mathrm{pp}}$, $\delta_{\mathrm{collar/end}}$, $\delta_{\mathrm{poly},q}$) for representative unconditional rows.}
\label{tab:budget}
\scriptsize
\setlength{\tabcolsep}{2.0pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Row & Exact $\lceil\log_{10} Q_0\rceil$ & Printed & $\delta_{\mathrm{tail}}$ & $\delta_{\mathrm{PNT}}$ & $\delta_{\mathrm{pp}}$ & $\delta_{\mathrm{collar/end}}$ & $\delta_{\mathrm{poly},q}$ \\
\midrule
Joint $\le 64.985$ & $10{,}629{,}881{,}607{,}017{,}424{,}472$ & $1.07{\times}10^{19}$ & $2.19{\cdot}10^{-5}$ & $3.95{\cdot}10^{-5}$ & $4.77{\cdot}10^{-9}$ & $2.13{\cdot}10^{-9}$ & $5.96{\cdot}10^{-17}$ \\
Joint $\le 64.99$ & $179{,}412{,}929{,}852{,}819{,}719$ & $1.80{\times}10^{17}$ & $6.96{\cdot}10^{-5}$ & $1.22{\cdot}10^{-4}$ & $3.75{\cdot}10^{-8}$ & $3.64{\cdot}10^{-8}$ & $3.20{\cdot}10^{-15}$ \\
Joint $\le 66.3$ & $29{,}638{,}917{,}899$ & $2.97{\times}10^{10}$ & $7.54{\cdot}10^{-3}$ & $2.51{\cdot}10^{-2}$ & $1.23{\cdot}10^{-4}$ & $1.28{\cdot}10^{-3}$ & $1.16{\cdot}10^{-8}$ \\
Joint $\mueff \le 100$ & $5{,}979{,}123$ & $5.98{\times}10^{6}$ & $2.21{\cdot}10^{-1}$ & $2.74{\cdot}10^{-1}$ & $1.06{\cdot}10^{-2}$ & $1.02{\cdot}10^{-1}$ & $2.55{\cdot}10^{-5}$ \\
Joint $\nulineff \le 100$ & $5{,}580{,}089$ & $5.59{\times}10^{6}$ & $2.21{\cdot}10^{-1}$ & $2.79{\cdot}10^{-1}$ & $1.09{\cdot}10^{-2}$ & $1.07{\cdot}10^{-1}$ & $2.69{\cdot}10^{-5}$ \\
$\zeta(3) \le 5.4197$ & $2{,}151{,}415{,}149{,}088{,}090{,}759$ & $2.16{\times}10^{18}$ & $7.10{\cdot}10^{-5}$ & $1.24{\cdot}10^{-4}$ & $2.81{\cdot}10^{-8}$ & $1.27{\cdot}10^{-9}$ & $3.20{\cdot}10^{-15}$ \\
$\zeta(3) \le 5.51389$ & $356{,}339{,}530$ & $3.57{\times}10^{8}$ & $5.59{\cdot}10^{-2}$ & $2.89{\cdot}10^{-1}$ & $4.08{\cdot}10^{-3}$ & $4.57{\cdot}10^{-3}$ & $8.32{\cdot}10^{-6}$ \\
$\zeta(3) \le 6.00$ & $1{,}650{,}214$ & $1.66{\times}10^{6}$ & $6.68{\cdot}10^{-1}$ & $1.10{\cdot}10^{0}$ & $8.02{\cdot}10^{-2}$ & $5.67{\cdot}10^{-2}$ & $1.16{\cdot}10^{-3}$ \\
$\zeta(2) \le 4.62675$ & $2{,}775{,}097{,}709{,}712{,}845{,}561{,}551$ & $2.78{\times}10^{21}$ & $2.70{\cdot}10^{-6}$ & $1.35{\cdot}10^{-5}$ & $3.31{\cdot}10^{-10}$ & $2.74{\cdot}10^{-12}$ & $1.32{\cdot}10^{-18}$ \\
$\zeta(2) \le 5.00$ & $1{,}641{,}242$ & $1.65{\times}10^{6}$ & $2.86{\cdot}10^{-1}$ & $6.48{\cdot}10^{-1}$ & $3.55{\cdot}10^{-2}$ & $1.26{\cdot}10^{-2}$ & $5.47{\cdot}10^{-4}$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}